\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,textwidth=157mm,textheight=239mm,headheight=14pt,headsep=16pt,centering]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor,booktabs,enumitem,array,tabularx}
\usepackage[hyphens]{url}
\definecolor{ink}{HTML}{183B50}
\definecolor{sea}{HTML}{16625D}
\definecolor{CrossRef}{HTML}{B51F38}
\definecolor{CiteLink}{HTML}{1753AE}
\definecolor{PaperLink}{HTML}{00734F}
\usepackage[colorlinks=true,linkcolor=CrossRef,citecolor=CiteLink,urlcolor=PaperLink,filecolor=PaperLink,bookmarksnumbered=true,bookmarksdepth=2]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{hypothesis}[theorem]{Hypothesis}
\theoremstyle{remark}

\numberwithin{equation}{section}
\setlist{leftmargin=2em,topsep=3pt,itemsep=2pt}

\AtBeginDocument{%
  \setlength{\abovedisplayskip}{6.5pt plus 2pt minus 3pt}%
  \setlength{\belowdisplayskip}{6.5pt plus 2pt minus 3pt}%
  \setlength{\abovedisplayshortskip}{3pt plus 2pt}%
  \setlength{\belowdisplayshortskip}{6pt plus 2pt minus 2pt}}
\allowdisplaybreaks[2]
\author{Santiago Pineda Montoya}
\address{Departamento de Matem\'aticas, Facultad de Ciencias, Universidad Nacional de Colombia, Medell\'in 050034, Colombia}
\email{sapinedamo@unal.edu.co}
\date{Revised version of the \href{https://www.alphaxiv.org/abs/2612.elliptic-non-wieferich-primes-complex-multiplication}{alphaXiv preprint}, 15 December 2026}
\newcommand{\OO}{\mathcal O}
\newcommand{\aaid}{\mathfrak a}
\newcommand{\pp}{\mathfrak p}
\newcommand{\HH}{\widehat h}
\newcommand{\Norm}{\mathrm N}
\newcommand{\Fp}{\mathbb F_p}

\newcommand{\ord}{\operatorname{ord}}

\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}
\title[CM orbits and elliptic non-Wieferich primes]{A logarithmic lower bound for elliptic non-Wieferich primes by complex multiplication}
\hypersetup{pdftitle={A logarithmic lower bound for elliptic non-Wieferich primes by complex multiplication},pdfauthor={Santiago Pineda Montoya},pdfsubject={Implications of Beal's conjecture, XIa}}
\begin{document}
\begin{abstract}
Let $E/\mathbb Q$ have complex multiplication by an order $R$ in
$K$ and let $P$ be a rational point of infinite order. Under $abc_K$
we obtain $\gg\log X$ split non-Wieferich primes up to $X$ with
squarefree reduction order $O(\log X)$. We give weighted asymptotics
for the endomorphism orbit, including angular and congruence restrictions.
Under a quantitative rational radical bound, for each fixed $r$
and every sufficiently large $M$ there are at least $r$ such primes
of common order $c_rM$, with full $M$-torsion in the orbit.
Under separate height estimates on torsion fields we obtain an
asymptotic for the simple primitive mass at every invertible ideal,
including ideals meeting the conductor. A quantitative version gives
relative error $O(1/\log\log [R:I])$. Outside one set of multipliers
$m$ of density zero, simultaneously for every $M\ge1$, at least
$(\log m)^{(\log 3)/2-o(1)}$ such primes have order $mM$ and
size at least $(mM)^{4-o(1)}$.
\end{abstract}
\maketitle
\markboth{Implications of Beal's conjecture, XIa}{CM orbits and elliptic non-Wieferich primes}
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}
Let $E/\QQ$ be an elliptic curve, $P\in E(\QQ)$ of infinite order and
$H=\HH_E(P)$, with $\HH_E=\tfrac12 h(x)+O_E(1)$.
For a prime $p$ of good reduction put $N_p=\#E(\Fp)$ and
$n_p=\ord(\overline P)$. Call $p$ \emph{non-Wieferich for $P$} if
$[N_p]P\not\equiv O\pmod {p^2}$ on the smooth group scheme.
Silverman \cite{Sil} obtained a conditional lower bound of order
$\sqrt{\log X}$ for $j=0,1728$. K\"uhn and M\"uller
\cite[Proposition 1.10]{KM} treat general elliptic curves over $\QQ$ under a radical height
inequality implied by uniform $abc$. See also \cite[Theorem 1.0.4]{Bh} for number fields.
A passage in Bhakta's thesis \cite[p.~126, before Conjecture 8.0.3]{BT}
also mentions a $\log X$ bound under a height conjecture. We make
no claim of priority for that scale in isolation. Our goals include
a weighted asymptotic, simultaneous constraints on the reduction
order and explicit constants in the lower bound. In particular,
the order will be logarithmic in the size cutoff even when the
prime itself is required to exceed an arbitrary $o((\log X)^2)$
threshold.
The square root reflects the quadratic height of $[n]P$.
Streng \cite{St} used ideals in the endomorphism order to obtain
primitive divisors. We ask how many of these primes occur to order
one and survive as distinct rational primes.

\begin{theorem}\label{main}
Suppose $E$ has complex multiplication by the order $\OO$ of
discriminant $\Delta$ in the imaginary quadratic field $K$. Assume
$abc$ over $K$. Then
\[
 \#\{p\le X:\ p\text{ split, non-Wieferich for }P,\
 n_p\text{ squarefree},\ n_p\le (\log X)/(3H)\}
 \gg_{E,P}\log X .
\]
One can additionally require that every prime dividing $n_p$ split
in $K$, that $(n_p,\Delta)=1$, and that the cyclic subgroup
generated by $\overline P$ be stable under $\OO$.
\end{theorem}
For split $p$ the endomorphisms act over $\Fp$ after choosing a
prime of $K$ over $p$. Stability is independent of that choice.
We omit a fixed finite set including bad and ramified primes, primes
at most five, and primes dividing the conductor of the order.

\subsection{An exact weighted version}
Write $w=|\OO^\times|$ and $\kappa=2\pi/(w\sqrt{|\Delta|})$.
For a rational prime $l$ set
\[
 c_l=\begin{cases}
 1-1/l&l\mid\Delta,\\
 1-1/l^2&l\nmid\Delta,\ l\text{ inert},\\
 (1-1/l)^2\big(1+2(1-1/l)/l\big)&l\nmid\Delta,\ l\text{ split}.
 \end{cases}
 \qquad \mathcal C=\kappa\prod_l c_l.
\]
The product is positive since $c_l=1+O(l^{-2})$ away from $\Delta$.
Let $\mathcal P(T)$ consist of split non-Wieferich primes with
$1<n_p\le T$ satisfying all the extra conditions in
Theorem~\ref{main}, including squarefreeness, and $p\nmid n_p$.
\begin{theorem}\label{mass}
Under the hypotheses of Theorem~\ref{main},
\[
                \sum_{p\in\mathcal P(T)}\log p
                     \sim \frac{\mathcal C H}{2}\,T^2 .
\]
The equivalent is unchanged after deleting all $p\le Y(T)$ for
$Y(T)=o(T^2)$.
\end{theorem}
This counts logarithmic mass ordered by the reduction order.
No positive density among primes bounded by size is asserted.

\subsection{Two size bounds and short ranges}
For split $p$ write $M_p=|\OO\overline P|$. There can be many
different annihilators with the same rational order. For instance,
under the assumptions of Theorem~\ref{main}, for
$T=\sqrt{(\log X)/(3H)}$ we obtain
\[
 \#\{p\le X:\ p\text{ split and non-Wieferich for }P,\quad
          T/2<n_p\le T,\quad M_p\le T^2\}\gg T\log T.
\]
This follows from Theorem~\ref{twoscales}, which counts distinct
pairs of conjugate annihilators up to separate bounds on $n_p$ and
$M_p$. The gain at this smaller order cutoff comes from the
different possible contents of the ideal. Theorem~\ref{localmass}
instead prescribes the position of a generator to within a shrinking
relative error, together with a congruence whose modulus can grow.

\subsection{Individual annihilators and variable torsion}
Put $R=\OO$, $\Phi_R(I)=|(R/I)^\times|$ and $V(M)=\Phi_R(MR)$.
The primitive mass with multiplicities is governed by $\Phi_R(I)$
by Streng~\cite[(4.4)]{St}. For the corresponding mass of simple
places, write $W_0(I)$ for half the sum of $\log\Norm\pp$ at
annihilator $I$, excluding residue characteristics dividing $[R:I]$.
Theorem~\ref{qorder} has absolute error $O(N/\log\log N)$ for
$N=[R:I]$ prime to $\Delta$. Theorems~\ref{r2F:main},
\ref{g:exact} and~\ref{g:many} treat unrestricted levels.
Under the varying-field estimate~\eqref{unif:abc} the first-order
formula becomes
\[
 W_0(I)=H\Phi_R(I)+O_{E,P}\big(\Phi_R(I)/\log\log N\big)
 \quad (I\text{ invertible}).
\]
For $I=nR$ with $n$ the product of the split primes up to $y$
away from $\Delta$, the ratio $\Phi_R(I)/N$ is of order
$1/\log y\asymp 1/\log\log N$ by Mertens' theorem and the prime
number theorem in progressions. Multiplying $I$ by one fixed prime
above a split prime away from $\Delta$ preserves this comparison
and makes $I$ asymmetric. Thus the earlier absolute error can reach
the main scale even among asymmetric ideals.

For $M=1$ the exponent $(\log3)/2$ in Theorem~\ref{g:many}
already follows on the coprime domain from Corollary~\ref{qmany}
and the normal order of the number of split prime divisors.
The additional assertions concern all levels at once and the lower
bound on the size of the prime. Proposition~\ref{g:qmany}
gives a slower growth statement under rational $abc$ alone. The density here is taken among
multipliers $m$. Each pair $(m,M)$ may have different primes.

\subsection*{Relation to earlier and concurrent work}
Here the conditions on an individual point and those on the whole
Mordell--Weil lattice must be distinguished. Wappler~\cite{Wap26}
studies the vanishing of the localization map on the entire
lattice modulo $p$. Our counting problem fixes a nontorsion point
and seeks primes where its local test is nonzero, imposing splitting
and reduction-order conditions at the same time. In comparing
with~\cite{Bh,BT}, the weighted asymptotic, the support of the
orders and stability under the endomorphism order are essential.
The calculation of strict Selmer groups in~\cite{PaperXIb} uses
the local information in a different way. Only its counting
applications need the distribution results here.

The main theorem of Streng~\cite{St} already gives primitive
divisors for all but finitely many invertible ideal indices. Here
the simultaneous requirements of multiplicity one, splitting and
a lower cutoff on the prime enter the count of realized pairs.
Maciejewski~\cite[Theorem~5.1]{Mac26} gives a density-zero
criterion for Wieferich primes under a logarithmic error bound
for weighted radicals. We impose the fixed-field height hypothesis
below and count non-Wieferich primes subject to small reduction
orders, without drawing a density conclusion.
For general polynomial squarefree densities see
Poonen~\cite[Theorem~3.2]{Poonen}. For our binary quadratic norm
we prove the sieve estimate directly in translated disks, with
both the centre and the congruence varying. The lattice estimate
itself requires no height conjecture.

The integer-base non-Wieferich estimate in
\cite[lines 14198--14204]{EMW} concerns the multiplicative group.
Our comparison in Theorem~\ref{sep} uses multiplicative independence
to remove small subgroups at elliptic primes.
The number-field $abc$ input is kept explicit here.
For the scope of the formal results reported by OpenAI see
\cite{Scope383}. We do not rely on a verification of the
specialization to this argument.

\subsection{Proof strategy and dependencies}
There are linearly many ideals of norm at most $T$, compared with
$O(\sqrt T)$ rational multipliers of degree at most $T$.
We apply M\"obius inversion to distinct primes before estimating
the loss from higher powers, and sum the errors over ideals.
Restricting to squarefree norms makes the rational order equal to
the ideal norm. The two prime ideals over a split prime then account
for exactly two contributions. This is where the rationality of
the point, in addition to that of the curve, is essential.

The basic $abc$ input occurs in Lemma~\ref{height}.
Section~\ref{quant} uses the stronger rate in
Hypothesis~\ref{qabc}. It inverts denominators before removing
higher powers, thereby charging the radical loss only once. For the CM theorems the
field is $K$ and the test points are $[\alpha]P$ for
$0\ne\alpha\in\OO$. In the comparison theorem for arbitrary elliptic
curves the field is $\QQ$ and the test points are integer multiples.
All statements about prime distribution are conditional on the indicated
height hypothesis. The ideal counts and the finite example are
unconditional. The assertion about primitive sums of three powers
usually called Beal's conjecture is not used to infer any height estimate.

\section{A radical estimate on the curve}
Use the absolute logarithmic Weil height $h$, with the convention
that $h(u/v)=\log\max\{|u|,|v|\}$ for coprime rational integers
$u,v$, $v\ne0$. We use the height machine and canonical height
pairing as in \cite[Chaps.~IV and VIII]{AEC}. All logarithms are natural.
For a number field $F$ and $Q\in E(F)\setminus\{O\}$ write
\[
 R_F(Q)=\frac{1}{[F:\QQ]}\!
   \sum_{\pp\notin S,\ \overline Q=O}\log\Norm\pp,\quad
 D_F(Q)=\frac{1}{[F:\QQ]}\!
   \sum_{\pp\notin S,\ \overline Q=O} v_{\pp}(t(Q))\log\Norm\pp .
\]
Here $S$ contains the bad places of an integral model and any fixed
finite exclusions, $t=-x/y$ is a parameter at $O$, and the valuations
take value one on uniformizers. The second sum is the normalized
logarithm of the denominator ideal away from $S$, since the pole
order of $x$ is two.

By $abc$ over $F$ we mean
$(1-\epsilon)h(z)\le R_{0,1,\infty}(z)+O_{F,\epsilon}(1)$ for
$z\in F\setminus\{0,1\}$ and each $\epsilon>0$. The right
side counts contacts with the three marks, once per finite prime
with the same normalized weights. For fixed $F$ the discriminant
term is constant.
\begin{lemma}\label{height}
Under $abc$ over $F$, as $\HH_E(Q)\to\infty$ on $E(F)$,
\[
 R_F(Q)=\HH_E(Q)+o(\HH_E(Q)),\qquad
 0\le D_F(Q)-R_F(Q)=o(\HH_E(Q)).
\]
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{height}]
The upper bound $R_F\le D_F\le \tfrac12 h(x(Q))$ follows from
the finite places. For the lower bound choose a Belyi function $f$
of degree $b$ over $F$ with $O$ over a mark. To construct it, compose
$x$ with a rational polynomial sending all branch values and infinity
into the three marks and branched only there. Start with the Galois
closure of the finite set of branch values over $\QQ$. If $r$
nonrational values remain, the monic polynomial having them as
simple roots maps them to zero and adds at most $r-1$ nonrational
critical values. Iterate until the set is rational. Adjoin rational
endpoints and rescale to $[0,1]$ with endpoints marked.
For an interior value $a/(a+b')$ with positive integers $a,b'$,
normalize $X^a(1-X)^{b'}$ to have maximum one on the interval.
This merges the two endpoints and sends that interior value to one,
introducing no further marks. Iteration terminates.

The reduced inverse image $D=f^{-1}\{0,1,\infty\}_{\rm red}$ has
degree $b$ by Riemann--Hurwitz. Outside finitely many places
contact with the marks is contact with $D$. Indeed, enlarge $S$ to
include places of bad reduction of the morphism and places where
distinct points of the support of $D$ collide. Away from these
places the two inverse images agree set-theoretically, independently
of the ramification indices. A finite enlargement of $S$ changes
the radical by $O(1)$, and for the required lower bound one can
always pass to this smaller radical. The contribution
away from $O$ is bounded by $h_{D-O}(Q)+O(1)$ by the local heights
of an effective divisor, since each positive intersection has
multiplicity at least one. The remaining local heights are bounded
below on the corresponding compact sets outside the support, since
they grow to $+\infty$ at that support. On $E$, for any fixed divisor $D'$,
\[
 h_{D'}(Q)=\deg(D')\HH_E(Q)+O_{D',E}(1+\sqrt{\HH_E(Q)}).
\]
Indeed a degree-zero divisor is equivalent to $(R)-(O)$ over a fixed
extension. Translation and Cauchy--Schwarz for the canonical height
pairing give the error term. Applying $abc$ to $f(Q)$ yields
\[
 (1-\epsilon)b\HH_E(Q)
 \le R_F(Q)+(b-1)\HH_E(Q)+O_\epsilon(1+\sqrt{\HH_E(Q)}).
\]
The finitely many marked points are harmless. Let $\epsilon$ decrease
to zero and use the upper bound.
\end{proof}

Equivalently, one can assume directly that for each $\eta>0$
the radical is at least $(1-\eta)\HH_E(Q)-O_{E,F,S,\eta}(1)$.
The proof of the lemma shows why the field need not vary. The map
to the projective line and the points at which $abc$ is evaluated
are defined over the same fixed field. Passing to an auxiliary
field to describe a divisor class has no effect on this fact.

\section{From ideals to rational primes}
The class number formula for the ring class field \cite{CM} gives
$[K(j(E)):K]=|\operatorname{Pic}(\OO)|$. Rationality of $j(E)$
makes every proper invertible ideal principal. The endomorphisms
are defined over $K$. Indeed, in characteristic zero their action on an
invariant differential embeds their algebra into $\overline{\QQ}$,
and Galois acts through its action on that copy of $K$. They extend
over the good reduction places. Through Section~\ref{quant} all ideal indices in the CM arguments have norm
coprime to $\Delta$ and therefore factor uniquely, as follows also
by extending and contracting in the maximal order away from the
conductor.

Let $\mathcal A$ consist of integral ideals of squarefree norm $m$
coprime to $\Delta$. Include the unit ideal. At each $l\mid m$ one
chooses exactly one of the two prime ideals of norm $l$, and
inert primes do not occur. Consequently $\OO/\aaid\simeq\ZZ/m\ZZ$
as rings. For $\aaid=(\alpha)$, $|\alpha|^2=m$ in the complex
embedding, and $\HH_E([\alpha]P)=mH$. Any two generators differ
by a unit acting by an automorphism, so the local orders do not change.

For a good prime ideal $\pp$ let $I_\pp$ be the annihilator of
$\overline P$ in $\OO$. Set
\[
 R(\aaid)=2R_K([\alpha]P),\qquad
 B(\aaid)=\sum_{I_\pp=\aaid}\log\Norm\pp,\qquad
 W(\aaid)=\sum_{\substack{I_\pp=\aaid,\ p\nmid m\\
             v_\pp(t([\alpha]P))=1}}\log\Norm\pp ,
\]
where $p$ lies below $\pp$ and places in $S$ are always omitted.
We take $S$ stable under conjugation. The valuations in $W$ refer to the formal parameter on the fixed
good model at $\pp$. Changing a generator by a unit acts by a
formal group automorphism, which preserves these valuations.
The first sum counts
$\aaid\subseteq I_\pp$ exactly, so
\[
 R(\aaid)=\sum_{\mathfrak b\mid\aaid}B(\mathfrak b),\qquad
 B(\aaid)=\sum_{\mathfrak b\mid\aaid}
   \mu(\aaid/\mathfrak b)R(\mathfrak b).
\]
Indeed every ideal containing $\aaid$ is a divisor, by the product
of fields description of $\OO/\aaid$. Here $\mu$ is the ideal
M\"obius function. Write $\varphi(m)$ for Euler's totient.
\begin{proposition}\label{L1}
Under $abc$ over $K$,
\[
 \sum_{\aaid\in\mathcal A,\ m=\Norm\aaid\le T}
 \big|W(\aaid)-2H\varphi(m)\big|=o(T^2).
\]
Moreover, for any $\delta>0$ the pointwise error is $o_\delta(m)$
uniformly on $\varphi(m)\ge\delta m$.
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{L1}]
Write $R(\mathfrak b)=2H\Norm\mathfrak b+e(\mathfrak b)$, where
$e(\mathfrak b)=o(\Norm\mathfrak b)$ by Lemma~\ref{height}.
Inversion of the main term gives $2H\varphi(m)$. There are
$O(U)$ ideals in $\mathcal A$ of norm at most $U\ge1$, by
counting their generators in a disk of radius $\sqrt U$ in $\OO$.
Consequently the total absolute error after inversion is at most
\[
 \sum_{\mathfrak b\in\mathcal A,\ \Norm\mathfrak b\le T}
 |e(\mathfrak b)|\,O(T/\Norm\mathfrak b)=o(T^2).
\]
For the pointwise assertion first bound $|e(\mathfrak b)|$
by $\epsilon\Norm\mathfrak b$ outside a fixed finite set.
The exceptional set costs $O_\epsilon(1)$, and the remaining sum is
at most $\epsilon m\prod_{l\mid m}(1+1/l)\le\epsilon m/\delta$.
If $v_\pp(t([\alpha]P))=j\ge2$, the loss in
passing from the radical to primes of valuation one is a single
$\log\Norm\pp$, bounded by $(j-1)\log\Norm\pp$. These primes
therefore cost at most
$2(D_K-R_K)([\alpha]P)=o(m)$, while the primes over divisors
of $m$ cost at most $2\log m$. For the summed estimate,
split at a fixed norm threshold above which the combined loss is
at most $\epsilon m$. The bounded norms contribute $O_\epsilon(1)$
and the tail contributes $O(\epsilon T^2)$. This proves both
assertions.
\end{proof}

\begin{lemma}\label{transfer}
For $m>1$, the prime ideals counted by $W(\aaid)$ lie over split
rational primes with $n_p=m$ and $p\nmid N_p$. More precisely,
\[
                  2\sum_{p\in\mathcal P(T)}\log p
                   =\sum_{\aaid\in\mathcal A,\ 1<\Norm\aaid\le T}W(\aaid).
\]
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{transfer}]
Conjugation sends $I_\pp$ to $I_{\bar\pp}$ since $P$ is rational.
An admissible ideal of norm greater than one is different from
its conjugate. An inert prime would therefore be impossible.
The additive order of $1$ in $\OO/\aaid$ is $m$, so
$n_p=m$ and the endomorphism orbit equals the cyclic subgroup.
Conversely a stable subgroup of the prescribed order has annihilator
of index $m$, since the map $\alpha\mapsto[\alpha]\overline P$
is onto it. Both places give conjugate ideals. Since $m>1$,
$p\nmid m$ and $N_p<2p$ for $p\ge7$, the divisibility $m\mid N_p$
excludes $p\mid N_p$.

The equality $[m]=[\bar\alpha][\alpha]$ and $p\nmid m$ imply
that $[\bar\alpha]$ preserves the formal parameter order because its
linear coefficient is a unit, since its product with the linear
coefficient of $[\alpha]$ is $m$. The same applies to $[N_p/m]$.
Thus order one for $[\alpha]P$ is exactly nonvanishing of $[N_p]P$
modulo $p^2$. In particular $\overline P$ has order $m$ and $[m]P$ is in
the first formal subgroup but outside the second. This also proves
that $p$ is primitive and occurs to the first power in the
denominator ideal at index $m$. The two places have residue degree
one and the same rational prime cannot have a second pair of
annihilators.
\end{proof}
\section{The squarefree norm average}
\begin{lemma}\label{count}
One has
\[
 \sum_{\substack{\aaid\in\mathcal A\\m=\Norm\aaid\le T}}
 \frac{\varphi(m)}m=\mathcal C T+o(T),\qquad
 \sum_{\substack{\aaid\in\mathcal A\\m=\Norm\aaid\le T}}
 \varphi(m)=\tfrac12\mathcal C T^2+o(T^2).
\]
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{count}]
Count nonzero generators $\alpha$ in the disk of radius $\sqrt T$,
dividing by $w$. Its area divided by the covolume of $\OO$ is
$2\pi T/\sqrt{|\Delta|}$. For finitely many primes impose the local
norm conditions, with weight $1-1/l$ where the norm has order one.
By lattice counting in fixed residue classes modulo the product of
the $l^2$, the factors multiply. At $l\mid\Delta$ the norm polynomial
modulo $l$ is a repeated linear factor, and precisely a proportion
$1/l$ is excluded. At an inert prime only the zero class modulo $l$
is excluded. At a split prime use the two coordinates of
$\OO/l^2\OO\simeq(\ZZ/l^2\ZZ)^2$. Norm order zero has probability
$(1-1/l)^2$, and order one has probability $2(1-1/l)^2/l$.
This gives exactly $c_l$.

For the tail, any nonzero element of an integral ideal $I$ has
squared absolute value at least $[\OO:I]$, since its principal
ideal is contained in $I$. By packing disks the number of nonzero
elements of $I$ under consideration is $O(T/[\OO:I])$, including
zero count for index greater than $T$. For $l\nmid\Delta$,
$l^2\mid\Norm(\alpha)$ requires membership in at most three
ideals of index $l^2$. The loss from the weight $1/l$ at a split
prime likewise costs $O(T/l^2)$ by the two ideals of index $l$.
Summing beyond a fixed cutoff justifies the product limit. Partial
summation gives the second identity.
\end{proof}

\begin{proof}[Proofs of Theorems~\ref{mass} and \ref{main}]
Combine Proposition~\ref{L1} and Lemmas~\ref{transfer} and \ref{count}.
The unit ideal costs $O(1)$. Removing small primes costs $O(Y)$ by
Chebyshev. Every prime counted satisfies
\[
 \log p\le 2D_K([\alpha]P)\le 2Hm+O_E(1)
\]
by its contribution to the denominator. Take
$T=(\log X)/(3H)$. For large $X$ all these primes lie below $X$.
Division of the total logarithmic mass by $\log X$ proves the count.
In fact letting $T=(1-\epsilon)(\log X)/(2H)$ instead proves
\[
 \liminf_{X\to\infty}
 \frac{\#\{p\le X:p\text{ split and non-Wieferich for }P\}}{\log X}
 \ge \frac{\mathcal C}{8H}.
\]
Here one first fixes $\epsilon>0$ and then lets it tend to zero.
\end{proof}

\subsection{The argument of the annihilator}
Fix an embedding $K\hookrightarrow\mathbb C$. The angle of a
generator $\alpha$ of $\aaid$ is defined modulo $2\pi/w$. Denote
this angle by $\theta(\aaid)$. The two annihilators over a prime in
$\mathcal P(T)$ have opposite angles. Define $\vartheta_p$ as
their common distance from zero on this circle, so
$0\le\vartheta_p\le\pi/w$.

\begin{corollary}\label{angular}
For any interval $J\subseteq[0,\pi/w]$ and $0\le u<v\le1$, the
hypotheses of Theorem~\ref{mass} imply
\[
 \sum_{\substack{p\in\mathcal P(T),\ uT<n_p\le vT\\
                  \vartheta_p\in J}}\log p
 =\frac{w|J|}{\pi}(v^2-u^2)\frac{\mathcal C H}{2}T^2+o(T^2).
\]
The formula still holds if $p\le Y(T)=o(T^2)$ is excluded.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{angular}]
In the lattice calculation of Lemma~\ref{count}, the angular
restriction takes a union of at most $2w$ sectors of relative
area $w|J|/\pi$. At a fixed finite modulus the boundary error for
each residue class is $O(\sqrt T+1)$, by counting fundamental
parallelograms meeting the two radial edges or the circular arc.
The uncontrolled primes in the tail have the same upper bound
as in the full disk. Partial summation and subtraction give the
factor $v^2-u^2$ for the norm interval. The absolute error in
Proposition~\ref{L1} also bounds its restriction to a union of
sectors. Both conjugates meet the same folded condition, so
Lemma~\ref{transfer} again divides the mass by two. The small
primes cost $O(Y(T))$.
\end{proof}

\subsection{Prescribing the action of endomorphisms}
\begin{corollary}\label{many}
Under the same hypotheses all but $o(T)$ ideals $\aaid\in\mathcal A$
of norm $m\le T$ occur as exact annihilators at split primes as in
Theorem~\ref{mass}, even with $p>Y(T)$ for any $Y(T)=o(T^2)$.
If $\varphi(m)\ge\delta m$ for fixed $\delta>0$ and $m$ is
sufficiently large, squarefree, coprime to $\Delta$ and supported
on split primes, then at least $2^{\omega(m)-1}$ distinct rational
primes occur at order $m$, without a lower cutoff on $p$.
Here $\omega$ counts distinct prime factors.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{many}]
The second assertion follows from the pointwise estimate in
Proposition~\ref{L1} and the two conjugates in Lemma~\ref{transfer}.
For the first, the sum of $m/\varphi(m)$ over these ideals is $O(T)$.
Indeed expand it as $\sum_{d\mid m}1/\varphi(d)$, and bound the
number of multiples of the at most $2^{\omega(d)}$ possible ideal
divisors of norm $d$ by $O(2^{\omega(d)}T/d)$. The sum converges
after division by $T$ by the Euler factors $1+2/(l(l-1))$.
Discarding $m<\delta T$ or $\varphi(m)/m<\delta$ thus costs
$O(\delta T)$ ideals. Each other missing ideal costs
$\ge 2H\delta^2T$ in the absolute error, which remains $o(T^2)$
after small primes have been removed. Now let $\delta$ tend to zero.
\end{proof}

For instance, take $m$ to be the product of the split primes in
$(z,2z]$. By the prime number theorem in fixed progressions
$\log m\sim z/2$, $\omega(m)\sim z/(2\log z)$ and $\varphi(m)/m\to1$.
Consequently infinitely many single orders admit at least
\[
 \exp\!\left((\log 2+o(1))\frac{\log m}{\log\log m}\right)
\]
distinct non-Wieferich primes. Each is a simple primitive prime
divisor of the rational denominator of $[m]P$ (the square root
of the denominator of its $x$-coordinate). In the Gaussian case
$\OO=\ZZ[i]$, for every root $u^2=-1\bmod m$ the ideal
$(m,i-u)$ occurs. Choosing the place over $p$ realizes
$[i]\overline P=[u]\overline P$. The roots $u$ and $-u$ give
the two orientations at one rational prime.

\subsection{A lower constant from the cost of one annihilator}
The individual height bound used above loses a factor that can be
recovered. Define
\[
 \mathcal D=\frac{\kappa}{\zeta(2)}
                 \prod_{l\mid\Delta}\frac{l}{l+1}.
\]
\begin{corollary}\label{better}
Under the hypotheses of Theorem~\ref{main}, and retaining its local
conditions but dropping the displayed cutoff on $n_p$, one has
\[
 \liminf_{X\to\infty}
 \frac{\#\{p\le X:p\in\bigcup_{T>1}\mathcal P(T)\}}{\log X}
 \ \ge\ \frac{\mathcal D}{4H}.
\]
The same conclusion holds with the additional restriction
$n_p\le g(X)\log X$ for any function $g(X)\to\infty$.
It remains valid if we require $p>Y(X)$, where $Y(X)=o((\log X)^2)$.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{better}]
Fix a cutoff $Z$ and put
$f_Z(m)=\prod_{l\mid m,\,l\le Z}(1-1/l)$.
For $m f_Z(m)\le T$ we have $m\ll_Z T$. The count of such ideals
in $\mathcal A$ is $\mathcal D_ZT+o_Z(T)$. Indeed separate the
finitely many possible divisibility patterns up to $Z$. In each
pattern rescale the disk bound on $m$ by $1/f_Z(m)$ and apply
the proof of Lemma~\ref{count}. Thus $\mathcal D_Z$ is the local
product there with weight $(1-1/l)^{-1}$ at norm order one
for $l\le Z$ and weight one for $l>Z$. At a split prime up to
$Z$ the factor is
\[
 (1-1/l)^2(1+2/(l-1))=1-1/l^2 .
\]
At inert primes the factor is already $1-1/l^2$, and at primes
of $\Delta$ it is $1-1/l$. The split factors beyond $Z$ are
$1+O(l^{-2})$. This proves $\mathcal D_Z\to\mathcal D$.

By Corollary~\ref{many} and Proposition~\ref{L1}, all but $o_Z(T)$
of the counted ideals have $0<W(\aaid)\le(2H+\epsilon)T$ for
each fixed $\epsilon>0$, since $\varphi(m)\le mf_Z(m)$.
By the first part of Corollary~\ref{many} we can require at
least one prime above the stated lower cutoff for all but
$o_Z(T)$ ideals, since $T$ will be a constant multiple of $\log X$.
Every prime in such a sum satisfies $\log p\le W(\aaid)$.
Take $T=\log X/(2H+\epsilon)$ and count each rational prime
at most twice. The result follows by taking the lower limit
first, then sending $Z$ to infinity and $\epsilon$ to zero.
\end{proof}

\subsection{An exact example at two composite orders}\label{example}
\begin{proposition}\label{gauss:example}
For $E:y^2=x^3-25x$ and $P=(-4,6)$, the primes $293,233$
have reduction order $65$ and $1753,313$ have reduction order $85$.
All four are non-Wieferich for $P$. At each order the two primes
realize every Gaussian orientation as the places above them vary.
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{gauss:example}]
Since $x(2P)=1681/144$,
the Nagell--Lutz theorem shows $P$ has infinite order.
Here $\mathcal D=1/\pi$ and the conditional lower constant is
$1/(4\pi H)$. The following
unconditional certificate uses at most nine multiples of $P$.
For $x_j=x(jP)$ we have $x_1=-4$, $x_2=1681/144$ and
\[
       x_{j+1}x_{j-1}=\frac{(25-4x_j)^2}{(x_j+4)^2}.
\]
Indeed the two chord slopes with $P$ and $-P$ are
$(y(jP)\mp6)/(x_j+4)$. Multiplying the two resulting abscissas
and substituting $y(jP)^2=x_j^3-25x_j$ gives the identity.
The table gives $x_j$ modulo $p^2$. Each entry after $x_2$ can
be checked by cross multiplication with the two preceding ones.
All divisors $x_{j-1}(x_j+4)^2$ used in it are units modulo $p$.
The four column headings are primes by trial division up to $41$.
\[
\begin{array}{c|rrrr}
 p&293&233&1753&313\\\hline
 (a,b)&(8,1)&(7,4)&(9,2)&(7,6)\\
 m=a^2+b^2&65&65&85&85\\\hline
 x_2&42340&17731&2027344&64644\\
 x_3&21587&8104&1193957&64996\\
 x_4&37364&46189&2915834&51027\\
 x_5&12014&53096&1854571&80285\\
 x_6&74944&29837&2170578&2714\\
 x_7&75219&18119&3019864&60199\\
 x_8&34871&&3001987&\\
 x_9&&&2172844&\\\hline
 (x_a+x_b)/p\bmod p&119&43&643&201
\end{array}
\]
For example $34871-4=119\cdot293$.
Each $p\equiv1\pmod4$, so $i$ lifts to a square root of $-1$
in $\ZZ_p$. The CM action is $(x,y)\mapsto(-x,iy)$.
The abscissas show $[a]\overline P=\pm[i b]\overline P$, hence
$[m]\overline P=O$. This order cannot be $1$ or $5$, since
$P$ is affine and order $5$ would imply $x_2=-x_1$ modulo $p$.
Indeed the action on $\langle\overline P\rangle$ is by a square
root of $-1$, as $b$ is a unit modulo $m$. At order $5$ these
roots are $\pm2$. At order $13$ they are $\pm 3/2$ and at
order $17$ they are $\pm4$. These two orders would imply
$x_3=-x_2$ or $x_4=-x_1$ respectively, again excluded by the
table. Thus the order is $m$.

One of $[a\pm ib]P$ belongs to the formal group. Its conjugate
factor acts there with unit linear coefficient since $p\nmid m$.
If $[m]P$ vanished modulo $p^2$, the first point would also
vanish modulo $p^2$, forcing $x_a+x_b=0\bmod p^2$. The last
row excludes this. As $m\mid N_p<2p$ and $p\nmid m$, the
non-Wieferich assertion follows. The two orientations at each
prime act by $\pm a/b\bmod m$, giving $\pm8,\pm18$ at $65$ and
$\pm38,\pm13$ at $85$. These exhaust the roots by the Chinese
remainder theorem.
\end{proof}

\section{Allowing arbitrary norms prime to the discriminant}
A split prime has two natural size parameters. The first is
$n_p$, the order of $\overline P$. The second is the number
$M_p$ of elements in the subgroup $\OO\overline P$. This
cardinality is independent of the chosen place above $p$, and
$n_p\mid M_p\mid N_p$. They agree when the subgroup generated by
$\overline P$ is stable. In this section we remove that restriction.

Let $\mathcal B$ consist of all nonzero integral $\OO$-ideals of
norm coprime to $\Delta$. For $\aaid\in\mathcal B$ put
\[
 m=\Norm\aaid,\qquad
 \Phi(\aaid)=|(\OO/\aaid)^\times|
 =m\prod_{\mathfrak q\mid\aaid}
      \left(1-\frac1{\Norm\mathfrak q}\right).
\]
Here and below $\mathfrak q$ runs over prime ideals prime to
$\Delta$. Put
\begin{align*}
 \kappa_0&=\kappa\prod_{l\mid\Delta}(1-1/l),\\
 \mathcal C_*&=\kappa_0\prod_{\mathfrak q}
             \left(1-\frac1{(\Norm\mathfrak q)^2}\right),&
 \mathcal D_*&=\kappa_0\prod_{\mathfrak q}
             \left(1+\frac1{\Norm\mathfrak q(\Norm\mathfrak q-1)}\right).
\end{align*}
Both products converge absolutely, since there are at most two
ideals above each rational prime and $\Norm\mathfrak q\ge l$ for
$\mathfrak q$ above $l$.

\begin{theorem}\label{general}
Assume the hypotheses of Theorem~\ref{main}. Let $\mathcal Q(T)$
consist of the split non-Wieferich primes outside the fixed exceptional
set with $1<M_p\le T$, $(M_p,\Delta)=1$ and $p\nmid M_p$. Then
\[
 \sum_{p\in\mathcal Q(T)}\log p
       \sim \frac{H\mathcal C_*}{2}\,T^2 .
\]
For every positive $g(X)\to\infty$,
\[
 \liminf_{X\to\infty}
 \frac{\#\{p\le X:p\in\mathcal Q(g(X)\log X)\}}{\log X}
 \ge \frac{\mathcal D_*}{4H}.
\]
In particular $\mathcal D_*>\mathcal D$. This improvement uses
the larger prime set and makes no squarefreeness assertion.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{general}]
\emph{Inversion.}
Use the definitions of $R,B,W$ from Section~3 with $\aaid\in\mathcal B$.
Every ideal containing $\aaid$ is still a divisor because localizing
at the primes of support gives discrete valuation rings. The same
inversion now gives
\[
  \sum_{\substack{\aaid\in\mathcal B\\\Norm\aaid\le T}}
          |W(\aaid)-2H\Phi(\aaid)|=o(T^2).
\]
Indeed the inverse convolution of the norm is $\Phi$ by the
prime-power formula for units in a finite local ring. There are
$O(T/\Norm\mathfrak b)$ multiples of each $\mathfrak b$, and the
two losses remain bounded by $2(D_K-R_K)([\alpha]P)+2\log m$.
This proves the estimate without any restriction on the exponents
in $\aaid$.

\emph{Transfer.}
An ideal in $\mathcal B$ fixed by conjugation is $(d)$ for some
positive integer $d$. At a split prime the two exponents must be
equal, and at an inert prime the unique prime ideal is already
generated by the rational prime. There are $O(\sqrt T)$ such ideals,
of total weight $O(T^{3/2})$ because $W\le R\le 2Hm+O_E(1)$.
They include all contributions at inert places. For an ideal not
fixed by conjugation the prime below must be split and
$M_p=m$ by the first isomorphism theorem. Since $p\nmid m$,
$m\mid N_p<2p$ and $m>1$, one has $p\nmid N_p$. The product
$[\overline\alpha][\alpha]=[m]$ is still valid. Applying
$[N_p/m]$ shows that valuation one is again equivalent to
the non-Wieferich test. Each split prime contributes twice, with
the same conclusion if its two places have identical annihilator.
Consequently
\[
 2\sum_{p\in\mathcal Q(T)}\log p
    =\sum_{\substack{\aaid\in\mathcal B\\\Norm\aaid\le T}}
            W(\aaid)+O(T^{3/2}).
\]

\emph{Averages.}
Counting generators in a disk and imposing only the finitely many
conditions at $l\mid\Delta$ gives
$A(U):=\#\{\aaid\in\mathcal B:\Norm\aaid\le U\}
 =\kappa_0 U+O(\sqrt U+1)$ for $U\ge1$.
Expand $\Phi(\aaid)/m$ as
$\sum_{\mathfrak b\mid\aaid}\mu(\mathfrak b)/\Norm\mathfrak b$.
After division by $T$, the summand in the mean for each
$\mathfrak b$ has absolute value at most
$O(1/(\Norm\mathfrak b)^2)$ by the bound for $A(T/\Norm\mathfrak b)$.
Dominated convergence thus yields $\mathcal C_*$, and partial
summation gives the first assertion. Likewise
\[
 \frac m{\Phi(\aaid)}
   =\sum_{\mathfrak b\mid\aaid}
               \frac{\mu(\mathfrak b)^2}{\Phi(\mathfrak b)}.
\]
The limiting mean with the same normalization is $\mathcal D_*$
by its convergent Euler product. As in Corollary~\ref{many},
the two exceptional ranges $m<\delta T$ and $\Phi(\aaid)<\delta m$
remove $O(\delta T)$ ideals. On their complement a zero of $W$
costs at least $2H\delta^2T$ in the absolute error, so there are
$o(T)$ zero weights altogether.

\emph{Lower constant.}
For a fixed $Z$ retain in $\Phi(\aaid)/m$ only the factors
with $\Norm\mathfrak q\le Z$, writing $f_Z(\aaid)$ for this
product. For each of the finitely many divisibility patterns,
the asymptotic for $A$ and inclusion-exclusion imply that its
density relative to $\mathcal B$ is the product of the individual
probabilities, where $\mathfrak q\mid\aaid$ has probability
$1/\Norm\mathfrak q$. Rescaling the norm cutoff on each pattern
as before gives
\[
 \#\{\aaid\in\mathcal B:mf_Z(\aaid)\le T\}
  =\kappa_0 T\prod_{\Norm\mathfrak q\le Z}
      \left(1+\frac1{\Norm\mathfrak q(\Norm\mathfrak q-1)}\right)
       +o_Z(T).
\]
Indeed for $q=\Norm\mathfrak q$ the mean of the reciprocal
factor is $1-1/q+(1/q)(1-1/q)^{-1}$. Since $m\ll_Z T$ and
$\Phi(\aaid)\le mf_Z(\aaid)$, the absolute error bound discards
only $o_Z(T)$ ideals with $W>(2H+\epsilon)T$. Discard also the
zero weights and the conjugation-invariant ideals. Each remaining
ideal gives a split rational prime with $\log p\le(2H+\epsilon)T$,
and at most two ideals can give the same prime. Take
$T=\log X/(2H+\epsilon)$. The inequality $M_p\le g(X)\log X$
holds eventually for every fixed $Z$. Let $X$ tend to infinity,
then $Z$ tend to infinity and $\epsilon$ decrease to zero.
Finally $\mathcal D=\kappa_0\prod_{l\nmid\Delta}(1-l^{-2})$
while $\mathcal D_*>\kappa_0$, proving the strict comparison.
\end{proof}

\section{Comparison with multiplicative orders}
Fix multiplicatively independent $b_1,\ldots,b_s\in\QQ^\times$,
$s\ge1$, and let $\Gamma_p$ denote the subgroup they generate
in $\Fp^\times$, excluding the finitely many undefined primes.
\begin{lemma}\label{pmass}
For $V\ge2$ one has $\sum_{|\Gamma_p|\le V}\log p\ll_b V^{1+1/s}$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{pmass}]
The $(\lfloor V^{1/s}\rfloor+1)^s>V$ products with exponents
between zero and $\lfloor V^{1/s}\rfloor$ have a collision modulo
each such prime. Hence $p$ divides the numerator of $b^e-1$ for
a nonzero vector $e$ of sup norm at most $V^{1/s}$. None is zero
by independence, each logarithmic size is $O_b(V^{1/s})$, and
there are $O_s(V)$ vectors.
\end{proof}

\begin{theorem}\label{sep}
In Theorem~\ref{main} one may also require
$|\Gamma_p|\gg_{E,P,b} n_p^{2s/(s+1)}$.
For an arbitrary elliptic curve over $\QQ$, under rational $abc$,
there are $\gg_{E,P,b}\sqrt{\log X}$ non-Wieferich primes $p\le X$
with $n_p\asymp_{E,P}\sqrt{\log X}$ and
\[
                       |\Gamma_p|\gg_{E,P,b} n_p^{3s/(s+1)} .
\]
In particular for one fixed $b\ne0,\pm1$ the ratio
$\ord_p(b)/n_p$ is at least a positive constant times $\sqrt{n_p}$
in the second assertion.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{sep}]
In the CM count on $(T/2,T]$, Lemma~\ref{pmass} with
$V=\xi T^{2s/(s+1)}$ deletes at most $O_b(\xi^{1+1/s}T^2)$
of the mass. Choose $\xi$ sufficiently small. For the second
assertion, apply Lemma~\ref{height} over $\QQ$ to $[m]P$.
The radical mass is $Hm^2+o(m^2)$ and loss from repeated
primes is $o(m^2)$. Ordinary M\"obius inversion extracts exact
reduction order $m$ with main term
$Hm^2\prod_{l\mid m}(1-l^{-2})$. The error is $o(m^2)$,
by summability of $\sum_{d\ge1}d^{-2}$ applied to the error at
indices $m/d$. Excluding $p\mid m$ costs $O(\log m)$.
For $m>1$ the inequalities $p\nmid m$, $m\mid N_p<2p$
give $p\nmid N_p$. The same formal parameter argument as before
proves the non-Wieferich condition. In particular the primes obtained
in both parts of the theorem are non-anomalous.

More precisely, let $L(T)$ be the logarithmic mass of the good
non-Wieferich primes with $1<n_p\le T$ and $p\nmid n_p$, still omitting
the fixed finite set. Then
\[
 L(T)=H\sum_{m\le T}m^2\sum_{d\mid m}\frac{\mu(d)}{d^2}
       +o(T^3)=\frac{H}{3\zeta(3)}T^3+o(T^3).
\]
In fact writing $m=dk$ reduces the main sum without $H$ to
$\sum_{d\le T}\mu(d)\sum_{k\le T/d}k^2$.
The sum of the error terms $O((T/d)^2)$ is $O(T^2)$.
Thus the mass on $(T/2,T]$ is asymptotic to $7HT^3/(24\zeta(3))$. Apply Lemma~\ref{pmass} with
$V=\xi T^{3s/(s+1)}$ and take $T=\sqrt{(\log X)/(2H)}$.
Each resulting prime has $\log p\le H T^2+O_E(1)<\log X$
for $X$ large. Dividing the remaining positive proportion of
$T^3$ by $\log X$ gives the asserted lower bound.
\end{proof}

\section{The rational order and the orbit size together}\label{contents}

Continue to use $\mathcal B$ of Section~5. For an ideal $\aaid$
write $n(\aaid)$ for the additive order of $1$ in $\OO/\aaid$,
and $m=\Norm\aaid$. Every such ideal can be written uniquely
\[
 \aaid=(d)\mathfrak b,\qquad
 \mathfrak b+\overline{\mathfrak b}=\OO,\qquad
 k=\Norm\mathfrak b,\qquad
 m=d^2 k,\quad n(\aaid)=dk,
\]
where $d$ is a positive integer, called the content here.
In fact at a split prime remove the lesser of the two exponents
from both, and at an inert prime remove its entire exponent.
This gives the largest $d$ with $\aaid\subseteq d\OO$.
A rational integer in $\aaid$ must have valuation at least the
larger split exponent and at least the inert exponent. This proves
the formula for $n(\aaid)$, including the case $(d,k)>1$.
Call $\mathfrak b$ primitive if its content is one.

\begin{lemma}\label{uniformphi}
Under $abc_K$, uniformly for $\aaid\in\mathcal B$ with
$\Phi(\aaid)\ge\delta m$ and fixed $\delta>0$,
\[
             W(\aaid)=2H\Phi(\aaid)+o_\delta(m).
\]
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{uniformphi}]
In the inversion for Theorem~\ref{general} the sum of the norms
of divisors with nonzero M\"obius coefficient is
\[
 m\prod_{\mathfrak q\mid\aaid}(1+1/\Norm\mathfrak q)
 \le m^2/\Phi(\aaid).
\]
The errors from bounded divisor norms are bounded independently
of $\aaid$. On all larger divisors the radical error is at most
$\epsilon$ times their norm. The valuation and residue-characteristic
losses are $o(m)$ as in Proposition~\ref{L1}. Let $\epsilon$ tend
to zero for fixed $\delta$.
\end{proof}

\begin{corollary}\label{singleorder}
Under $abc_K$, take $n$ prime to $\Delta$ with
$\varphi(n)\ge\eta n$ for fixed $\eta>0$. For all sufficiently
large such $n$ there are at least
\[
 \frac12\left(\prod_{\substack{l^j\parallel n\\ l\ {\rm split}}}
                            (2j+1)-1\right)
\]
distinct split non-Wieferich primes with $n_p=n$ and
$M_p\mid n^2$. Each is a simple primitive divisor at index $n$.
Consequently along a sequence of orders this lower bound is
$\exp((\log 3+o(1))\log n/\log\log n)$.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{singleorder}]
At $l^j\parallel n$ split, the two ideal exponents must have
maximum $j$, giving $(j+1)^2-j^2=2j+1$ choices. At an inert
prime there is one choice. Only $(n)$ is fixed by conjugation.
Every choice has $n\mid m\mid n^2$ and
$\Phi(\aaid)/m\ge(\varphi(n)/n)^2$. By Lemma~\ref{uniformphi}
every such ideal has positive weight once $n$ is sufficiently
large. Apart from $(n)$ the transfer in Theorem~\ref{general}
produces split primes, with exactly two conjugate ideals per
prime. The formal order of $[n]P$ is one because $[m]P$ has
that order and $p\nmid m$. For the last assertion take the product
of split primes in $(z,2z]$ as in Corollary~\ref{many}. The extra
choice at each split prime allows both factors of $(l)$ to
occur. Thus these primes need not give a stable cyclic subgroup.
\end{proof}

Set $\lambda_\Delta=\prod_{l\mid\Delta}(1-1/l)$.
Call an unordered pair $\{\aaid,\overline{\aaid}\}$ realized
above $Y$ if its ideals are distinct and occur at the two places
above a split non-Wieferich prime $p>Y$ with $p\nmid M_p$.
Only ideals in $\mathcal B$ are counted.
\begin{theorem}\label{twoscales}
Assume $abc_K$. Suppose $T\le V\le T^2$, $V/T\to\infty$
and $0\le Y\le T^2$. The number of realized pairs with
$n(\aaid)\le T$ and $\Norm\aaid\le V$ is
\[
        \left(\frac{\lambda_\Delta\mathcal D}{2}+o(1)\right)
                      T\log(V/T).
\]
Imposing $T/2<n(\aaid)\le T$ instead halves the leading constant.
In either case all but a vanishing proportion of the eligible
pairs are realized. The realizing prime can always be required
to satisfy $\log p\le 2HV+O_E(1)$.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{twoscales}]
\emph{Counting the ideals.}
The number of primitive $\mathfrak b\in\mathcal B$ of norm
at most $U\ge1$ is
\[
 \sum_{\substack{d\le\sqrt U\\(d,\Delta)=1}}\mu(d)A(U/d^2)
      =\mathcal D U+O(\sqrt U\log(2U)),
\]
using $A$ from Theorem~\ref{general}. Indeed the resulting
density is $\kappa_0\prod_{l\nmid\Delta}(1-l^{-2})$ and the
discarded tail of $\sum d^{-2}$ is $O(U^{-1/2})$.
Put $D=V/T$. For $d\le D$ the bound on $k$ is $T/d$,
and for $d>D$ it is $V/d^2$. The latter range costs
$O(\sum_{d>D}V/d^2)=O(T)$. The former gives
\[
 \mathcal D T\sum_{\substack{d\le D\\(d,\Delta)=1}}\frac1d
       +O(T)=\mathcal D\lambda_\Delta T\log D+O(T).
\]
Here inclusion-exclusion gives the harmonic sum, and the errors
sum to $O(T)$ since on $T/2^{j+1}<d\le T/2^j$ they cost
$O(T(j+1)2^{-j/2})$. The same calculation on $d\le D$ with
$T/(2d)<k\le T/d$ gives half the main term. Fixed ideals have
$k=1$ and cost at most $O(T)$.

\emph{Losses.}
For either range we can discard the entire tail $d>D$. The
sum of $\log(m/\Phi(\aaid))$ over the rest is $O(T\log(2D))$.
Indeed this logarithm is at most $4\sum_{l\mid dk}1/l$.
For the primes of $d$, summing $T/d$ over multiples of $l$
costs $O(T\log(2D)/l)$. For the primes of $k$, divisibility
of $\mathfrak b$ by one of at most two ideals of norm $l$
costs $O(T/(dl))$ for each $d$, by the bound on $A$. The
additional weight $1/l$ makes both sums converge.
Thus the number for which $\Phi(\aaid)<\delta m$ is
$O(T\log(2D)/\log(1/\delta))$. Those with $m<T$ cost $O(T)$
by the estimate for $A$.

On the remaining ideals Lemma~\ref{uniformphi} gives
$W(\aaid)\ge H\delta T$ for $T$ large. After excluding the fixed
ideals, each rational prime occurs in at most two weights.
Thus primes $p\le Y$ can account for the entire weight of
at most $O(Y/(\delta T))=O(T/\delta)$ ideals, by Chebyshev.
Divide the count by $T\log D$, let $T$ tend to infinity and
then $\delta$ to zero. Pair the conjugates, using the transfer
from Theorem~\ref{general}. Finally every contributor satisfies
$\log p\le2Hm+O_E(1)$ by the individual height bound.
\end{proof}

Taking $V=T^2$, $Y=T^2$ and $T=\sqrt{(\log X)/(3H)}$ proves
the smaller-order assertion of the introduction. Different
pairs always give different primes. The equivalent for pairs
does not give an equivalent for the number of primes, since one
ideal may have several prime divisors of the required type.

\section{Moving disks and congruence conditions}\label{local}

Here the size and the direction of the generator vary together.
The global absolute error in Theorem~\ref{general} could absorb
the entire mass of a small disk. We instead prove the local
estimate using Lemma~\ref{uniformphi} and a sieve within that disk.

Let $T\to\infty$, $|z|^2=T$ in the chosen complex embedding,
$b\ge1$ an integer prime to $\Delta$, and $\rho\in\OO$ with
$(\Norm\rho,b)=1$. Put
\[
 \mathcal W=\{\alpha\in\OO:\ |\alpha-z|\le bR,\quad
             \alpha\equiv\rho\pmod{b\OO}\},\qquad
           R\to\infty,\quad bR=o(\sqrt T).
\]
All parameters may vary with $T$. In addition to $\mathcal A$
and $\mathcal B$, let $\mathcal U$ be the primitive ideals in
$\mathcal B$. For $\mathcal J$ one of these three sets define
\[
 C_{\mathcal J}(b)=\frac{2\pi}{\sqrt{|\Delta|}}
                      \prod_{l\nmid b} f_{\mathcal J,l}.
\]
For $l\mid\Delta$ all three factors are $1-1/l$. Otherwise
they are given by
\[
\begin{array}{c|cc}
 &l\text{ inert}&l\text{ split}\\\hline
 \mathcal B&1-l^{-4}&(1-l^{-2})^2\\
 \mathcal U&1-l^{-2}&(1-1/l)^2(1+2/l)\\
 \mathcal A&1-l^{-2}&(1-1/l)^2(1+2(1-1/l)/l).
\end{array}
\]
They are positive, at most one and $1+O(l^{-2})$ away from
$\Delta$. In particular the constants are bounded above and
away from zero independently of $b$.

\begin{theorem}\label{localmass}
Assume $abc_K$ and the respective size conditions
\[
\begin{array}{ll}
 \mathcal B & \log T=o(R^2\log R),\\
 \mathcal U & \log T=o(R\log R),\\
 \mathcal A & \sqrt T=o(R^3\log R),\qquad b=o(R\sqrt{\log R}).
\end{array}
\]
Let $\nu_p(\mathcal W,\mathcal J)$ count the places above a split
prime $p$ whose annihilator is in $\mathcal J$ and has a generator
in $\mathcal W$. Then over split non-Wieferich primes with
$p\nmid M_p$ outside the fixed exclusions,
\[
 \sum_{p>Y}\nu_p(\mathcal W,\mathcal J)\log p
     =2H C_{\mathcal J}(b)TR^2+o(TR^2)\qquad (Y=o(TR^2)).
\]
The estimate holds along every choice of the parameters satisfying
these conditions. In particular $\gg R^2$ distinct rational primes
occur, all with $\log p\le (2H+o(1))T$. For $\mathcal U$ and
$\mathcal A$ we also have $n_p=M_p$, and for $\mathcal A$
this common order is squarefree.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{localmass}]
\emph{Lattice calculation at finitely many primes.}
Writing $\alpha=\rho+b\beta$ puts $\beta$ in a disk of radius $R$
in the lattice $\OO$, with arbitrary centre. Put
$A_0=2\pi/\sqrt{|\Delta|}$. There are $A_0 R^2+O(R+1)$ points
by the boundary estimate for a lattice disk. We count generators,
so there is no division by $w$. For an ideal $I$ of index $q$
prime to $b$, the condition $\alpha\in I$ imposes one residue
class on $\beta$ modulo $I$. Distinct points of this class are
at least $\sqrt q$ apart, as in Lemma~\ref{count}. Thus the count
is $O(1+R^2/q)$ with an absolute packing constant.

On admissible generators use the weight
$F(\alpha)=\Phi((\alpha))/|\alpha|^2$, and give excluded ones
weight zero. At primes dividing $b$ the norm is a unit. At the
other primes, impose the local rules only up to a fixed $Z$
larger than every prime divisor of $\Delta$.
The Chinese remainder theorem and the fixed-modulus disk estimate
give the product of the indicated factors at these primes, times
$A_0R^2$, with error $O_Z(R+1)$. This is uniform in $b$ since
primes dividing it are simply omitted, and at the other primes
multiplication by $b$ permutes the residue classes. For $\mathcal B$
a prime ideal of norm $q$ divides with probability $1/q$, in
which case the weight has factor $1-1/q$. For $\mathcal U$ a
split prime permits two nonzero coordinates or exactly one zero
coordinate modulo $l$. The latter case has weight $1-1/l$.
At inert primes primitivity excludes the zero residue.
The $\mathcal A$ computation is the one in Lemma~\ref{count}.

\emph{The weight beyond $Z$.}
For prime ideals of norm $Z<q\le R^2$ the total possible loss
from factors $1-1/q$ is
\[
 \ll \sum_{Z<q\le R^2}\frac{R^2}{q^2}\ll R^2/Z,
\]
counting at most two prime ideals of each norm. For $q>R^2$
there are $O(\log T/\log R)$ divisors of any one $(\alpha)$
because $|\alpha|^2=(1+o(1))T$. Their reciprocal sum is
$O(\log T/(R^2\log R))=o(1)$ under any of the three conditions.
These arguments can also be applied to all the primes at once,
with $-\log(1-1/q)\le 2/q$. Consequently on the admissible points
\begin{equation}\label{logcost}
     \sum_{\alpha\in\mathcal W,\ (\alpha)\in\mathcal J}
                        \log(1/F(\alpha))=O(R^2).
\end{equation}

\emph{Primitivity.}
For $\mathcal U$ and $\mathcal A$ we must remove points
in $l\OO$ for $l>Z$. Up to $R^2$, the cost is
$O(R^2/Z+R^2/\log R)$, by packing with index $l^2$ and the
elementary prime count. For larger $l$ fix a basis of $\OO$
and write $\alpha=(x,y)$ in it. There are $O(R)$ first coordinates.
If $x=0$ there are at most $O(R)$ points on this line. Otherwise
$|x|\ll\sqrt T$ gives $O(\log T/\log R)$ possible prime divisors
$l>R^2$. Each forces the second coordinate of $\beta$ into a
single class modulo $l$, since $l\nmid b$. Its range has length
$O(R)$, hence at most one value occurs for large $R$. The cost
is $O(R+R\log T/\log R)=o(R^2)$.

\emph{Squarefree norms.}
For $\mathcal A$, after enforcing primitivity the only remaining
obstructions are divisibilities by the square of a split prime
ideal of norm $l$. Choose $L$ such that
\[
   \max(R^2,b^2,\sqrt T/R)=o(L),\qquad L=o(R^2\log R).
\]
Such a choice exists since
$\max(R^2,b^2,\sqrt T/R)=o(R^2\log R)$, so one may take the geometric
mean of these two scales. Up to $L$ the cost from $l>Z$ is
$O(R^2/Z+L/\log L)$ by the same packing argument.
For $l>L$ the prime ideal is principal, say $(\pi)$.
Write $\alpha=\pi^2\gamma$ with $0<|\gamma|\ll\sqrt T/L$.
For fixed $\gamma$ any two possible $\pi_1,\pi_2$ satisfy
\[
 |\pi_1-\pi_2|\,|\pi_1+\pi_2|\le 2bR/|\gamma|,
 \qquad |\pi_i|\asymp T^{1/4}|\gamma|^{-1/2}.
\]
The larger of the two factors is at least $|\pi_1|$. Fixing
one solution therefore puts all others in two disks about its
two signs of radius $O(bR T^{-1/4}|\gamma|^{-1/2})$.
Counting all lattice points in these disks bounds the total by
\[
 \ll \sum_{0<|\gamma|\ll\sqrt T/L}
       \left(1+\frac{b^2R^2}{\sqrt T|\gamma|}\right)
 \ll \frac{T}{L^2}+\frac{b^2R^2}{L}=o(R^2).
\]
Here the reciprocal length sum up to $U$ is $O(U)$ by dyadic
annuli, and $b^2=o(L)$. If the range is empty its contribution
is zero. This completes the squarefree sieve.

\emph{Passage to prime weights.}
Sending $Z$ to infinity in the preceding bounds gives
$\sum_{\alpha\in\mathcal W}F(\alpha)=C_{\mathcal J}(b)R^2+o(R^2)$.
For $F(\alpha)\ge\delta>0$ apply Lemma~\ref{uniformphi}.
By \eqref{logcost} the admissible points below this threshold
number $O(R^2/\log(1/\delta))$. Each contributes $O(T)$ to
both the actual and predicted weights, by the height upper bound.
Letting $\delta$ decrease to zero therefore gives
\[
 \sum_{\alpha\in\mathcal W,\ (\alpha)\in\mathcal J}
 W((\alpha))=2H C_{\mathcal J}(b)TR^2+o(TR^2).
\]
A disk of radius $o(\sqrt T)$ here cannot contain two associates,
since the unit group is finite. Conjugation-fixed ideals have
generators on the finitely many lines through the units and the
origin. Each line contains $O(R+1)$ points of the prescribed
coset in the disk, by its minimum spacing $b$. Their entire
weight is $o(TR^2)$, including any contributions at inert places.
Transfer as in Theorem~\ref{general} counts the remaining places
with the stated multiplicity. Removing $p\le Y$ costs $O(Y)$.
Each rational prime has multiplicity at most two and satisfies
the individual height bound, which proves the claim on distinct
primes. The assertions about orders follow from the content formula.
\end{proof}

\begin{corollary}\label{prescribed}
Under $abc_K$ take $T=(\log X)/(3H)$, $R=T^{1/6}$ and an integer
$b\ge1$ prime to $\Delta$ with $b=o(T^{1/6}\sqrt{\log T})$. For every unit $c\bmod b$ and
every $z$ with $|z|^2=T$, there are $\gg T^{1/3}$ split
non-Wieferich primes $T<p\le X$ with a generator in the disk
of radius $bT^{1/6}$ about $z$, stable cyclic subgroup and
\[
 n_p\text{ squarefree},\qquad n_p\equiv c\pmod b,\qquad
                |n_p-T|\le 2bT^{2/3}+b^2T^{1/3}.
\]
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{prescribed}]
There is $\rho$ of norm $c\bmod b$. At a split prime use
the pair $(1,c)$. At an inert prime $l$ the finite field norm
onto $\mathbb F_l^\times$ is surjective. Given a solution modulo
$l^j$, multiplication by $1+l^j u$ changes its norm by the
factor $1+l^j\operatorname{Tr}(u)$ modulo $l^{j+1}$. The trace
on the residue fields is onto, including in characteristic two.
Combine the lifts by the Chinese remainder theorem.
Theorem~\ref{localmass} for $\mathcal A$ applies with $Y=T$,
and $2HT+o(T)<\log X$. Finally $n_p=|\alpha|^2$ and
$||\alpha|-\sqrt T|\le bR$ give the displayed bound.
\end{proof}

\section{An estimate at every prescribed split order}\label{quant}

The pointwise argument in Lemma~\ref{uniformphi} applies to
orders with a lower bound on the totient ratio. To remove that
restriction in the stable case we use the following quantitative
input, with $h$ and $R_{0,1,\infty}$ normalized as in Section~2.
Write $L(u)=\log\log(e^e+u)$.

\begin{hypothesis}\label{qabc}
For the fixed imaginary quadratic field $K$, uniformly in
$z\in K\setminus\{0,1\}$,
\[
 h(z)-R_{0,1,\infty}(z)
                  \ll_K 1+h(z)/L(h(z)).
\]
\end{hypothesis}

This is a separate rate assumption. One sufficient input is the
fixed-field specialization of the last conjunct of
\texttt{AbcInequalityFields.Statement} in the
Alp\"oge--Anonymous--Claude project~\cite{AAC}. Compare
\cite[\S V, item~5, (13)]{AlpFields} and the verification report
of Sutherland~\cite{Suth}. Specifically it suffices,
with a fixed $C>0$, that for each integer $j\ge0$
\[
 h(z)\le(1+1/(j+1))R_{0,1,\infty}(z)
                 +\exp(\exp(C(j+2))).
\]
In the published statement the radical sums the logarithms
of absolute prime norms when either $z$ or $z-1$ is a nonunit,
then divides by the field degree, as in Section~2. For fixed
$K$, the additional term has the form
\[
 2^{2^{2^{16}(j+2)}}\left(\frac{\log |D_K^{\rm abs}|}{2}
              +(1+\log 2)^{2^{2^{13}(j+2)}}\right),
\]
where $D_K^{\rm abs}$ denotes the field discriminant.
Both factors are absorbed by increasing $C$. If the radical already exceeds
the height the desired bound is automatic. Otherwise take
$j=\lfloor L(h(z))/(2C)\rfloor$. The additive term is then at
most $\exp(O_K(\sqrt{\log(e^e+h(z))}))$, giving
Hypothesis~\ref{qabc}. We state the precise analytic input so that
the argument can be checked independently of any identification
between the formal statements and their mathematical descriptions.
No such rate is inferred from the qualitative $abc_K$ hypothesis.

For an integer $n$ prime to $\Delta$ put
$\omega_s(n)=\#\{l\mid n:l\text{ splits in }K\}$.

\begin{theorem}[Prescribed annihilators]\label{qorder}
Assume Hypothesis~\ref{qabc}. Uniformly for ideals
$\aaid\in\mathcal B$ of norm $m$, as $m\to\infty$,
\[
      W(\aaid)=2H\Phi(\aaid)+O_{E,P}(m/L(m)).
\]
If no split prime divides $\aaid$ on both sides, the error is
$O_{E,P}(L(m)^{-1/2})$ relative to the main term.
For every sufficiently large $n$ coprime to $\Delta$ having
a split prime divisor, at least $2^{\omega_s(n)-1}$ distinct
split non-Wieferich primes have $n_p=n$. They realize every
choice of a side at each split prime, up to conjugation, with
the full exponent of $n$ on that side and zero on the other.
If $n$ is supported entirely on split primes, these realizations
have $M_p=n$ and the cyclic subgroup is stable. No squarefreeness
or lower bound on $\varphi(n)/n$ is required.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{qorder}]
\emph{First invert with multiplicities.}
Set
\[
 B^*(\aaid)=\sum_{I_\pp=\aaid}
       v_\pp(t([\alpha]P))\log\Norm\pp,\qquad \aaid=(\alpha).
\]
As before, all sums omit $S$. We give the argument with our
height normalization, following the primitive denominator
calculation of Streng~\cite[Corollary~3.14, Lemma~3.23 and
the proof of the Main Theorem in \S3]{St}. The unconditional
estimate is
\begin{equation}\label{multinv}
 B^*(\aaid)=2H\Phi(\aaid)+O_{\epsilon,E,P}(m^\epsilon).
\end{equation}
Indeed
\[
 2D_K([\alpha]P)
   =2Hm+O_{E,P}(\log(2m)L(m)^4).
\]
The contribution of the archimedean places omitted on the left
is bounded by the elliptic logarithm estimate
\cite[Corollary~3.14]{St}. For clarity, at a fixed finite place
in $S$ a sufficiently small formal subgroup is preserved by
$\OO$ and the logarithm linearizes its action there. One can
choose this subgroup by taking a common small disk for a fixed
integral basis of $\OO$ and using the formal logarithm, since
the derivatives are integral at the place. Choose a fixed
integer $k\ge1$ taking $P$ into that open subgroup, by compactness.
Then $\log_E([k\alpha]P)$ is the product of the image of $\alpha$
under the differential embedding and the fixed nonzero logarithm
of $[k]P$. Its valuation is $O(1+\log m)$ since
$\alpha\bar\alpha=m$. If $[\alpha]P$ itself belongs to this
subgroup, its logarithm differs by the fixed factor $k$. Outside
the subgroup the local contribution to $h(x)$ is bounded by
compactness. This proves the displayed estimate by
$h(x([\alpha]P))=2mH+O_E(1)$ and $[K:\QQ]=2$.

Outside $S$ the formal logarithm is an isometry on the kernel
of reduction, as these primes are unramified and $p\ge7$.
If $I_\pp=\mathfrak b\mid\aaid$ and
$\mathfrak b=(\beta)$, the increase in formal valuation from
$[\beta]P$ to $[\alpha]P$ is exactly the valuation of the
differential of $\alpha/\beta$. This is at most $v_\pp(m)$
since $\Norm(\aaid/\mathfrak b)$ divides $m$. Hence
\[
 0\le2D_K([\alpha]P)-\sum_{\mathfrak b\mid\aaid}B^*(\mathfrak b)
                   \le 2\log m .
\]
M\"obius inversion proves~\eqref{multinv}, as there are at most
$\tau(m)^2\ll_\epsilon m^\epsilon$ divisors and the logarithmic
factors can be absorbed by first taking a smaller exponent.

\emph{Delete repetitions only at the final ideal.}
The proof of Lemma~\ref{height} with Hypothesis~\ref{qabc}
applied to its fixed Belyi function gives
\[
    0\le D_K([\alpha]P)-R_K([\alpha]P)\ll_{E,P}m/L(m).
\]
Indeed the height of its argument is $bmH+O(1+\sqrt m)$, where
$b$ is the fixed degree, and every divisor height error is
$O(1+\sqrt m)$. For valuation $j\ge2$ the whole discarded
multiplicity is at most $2(j-1)$. The first powers over $p\mid m$
cost at most $2\log m$, so
\[
 0\le B^*(\aaid)-W(\aaid)
      \le4(D_K-R_K)([\alpha]P)+2\log m.
\]
Together these bounds give the absolute error, with no product
of reciprocal prime factors multiplying the radical loss.

\emph{The split-prime saving.}
The prime number theorem in fixed progressions with its classical
error term and partial summation give
$\sum_{l\le y,\ l\ {\rm split}}1/l=\tfrac12\log\log y+O_K(1)$.
For a product of distinct primes dividing $m$, the reciprocal
sum beyond $y=\log m$ is at most
$\log m/(y\log y)$. Inert primes in $\Phi(\aaid)/m$ contribute
factors $1-l^{-2}$, whose product is bounded away from zero.
If each split prime occurs on at most one side, the reciprocal
sum estimate therefore gives $\Phi(\aaid)/m\gg_K L(m)^{-1/2}$.
This proves the relative estimate. For $l^j\parallel n$ use
the exponents $(j,0)$ or $(0,j)$ at a split prime and $j$ at
the unique prime above an inert $l$. Then $n(\aaid)=n$,
$n\mid m\mid n^2$ and the ideals occur in distinct conjugate
pairs. Theorem~\ref{general}'s transfer and the content formula
give all assertions. In particular $p\nmid m$, so the valuation
one condition for $[m]P$ is equivalent to that for $[n]P$.
\end{proof}

\begin{corollary}[Almost all choices at a single order]\label{qmany}
Under Hypothesis~\ref{qabc} let $n\to\infty$ through integers
coprime to $\Delta$ with $\omega_s(n)>0$. At each split
$l^j\parallel n$ take any conjugation-invariant collection of
$k_l$ pairs of exponents with maximum $j$, including $(0,j)$
and $(j,0)$. Suppose
\[
        J=\max_l k_l=o(\log L(n)).
\]
At least $(1-o(1))\big(\prod_l k_l-1\big)/2$ distinct split
non-Wieferich primes have order $n$ and realize these choices.
In particular one can take $k_l=3$ at every split prime, with
no restriction on the exponents of $n$, or take all $2j+1$
possibilities if the largest split exponent is
$o(\log\log\log n)$.
\end{corollary}

\begin{proof}[Proof of Corollary~\ref{qmany}]
Give the choices the independent uniform distribution, keeping
the forced inert exponents. Write $S_n=\sum_{l\mid n,\ l\ {\rm split}}1/l$
and let $Z$ be the sum of $1/l$ over the split primes at which
just one side is used. Then
\[
   \log(m/\Phi(\aaid))\le 2S_n-Z+O_K(1),\qquad
    S_n\le\tfrac12\log L(n)+O_K(1).
\]
The first inequality follows by expanding $-\log(1-1/l)$
with summable quadratic errors. If $S_n\le\tfrac14\log L(n)$,
all weights are positive for sufficiently large $n$, by
Theorem~\ref{qorder} and $n\le m\le n^2$. Otherwise
$\mathbb E Z\ge 2S_n/J\to\infty$ and
$\operatorname{Var}Z\le\sum_l l^{-2}=O(1)$. Chebyshev's
inequality gives $Z\ge\mathbb E Z/2$ for all but a vanishing
proportion of choices. For these the relative error is
$O_{E,P}(\exp(-Z))=o(1)$. There is at most one conjugation-fixed
ideal. In the second case the number of choices tends to
infinity, so discarding it and pairing the other successful
choices gives the stated result. In the first case one can
discard it directly. Each distinct pair supplies a distinct
prime by uniqueness of the annihilator at each place.
\end{proof}

\section{A fixed multiplier at every torsion level}\label{sec:r2F}
Write $R=\OO$ for the CM order and $f$ for its conductor in $\OO_K$.
From this point on we allow invertible integral ideals of arbitrary
norm. For nonzero $I$ put
\[
 d(I)=[R:I],\qquad \Phi_R(I)=|(R/I)^\times|,\qquad
 V(M)=\Phi_R(MR)=M^2\prod_{\mathfrak q\supseteq MR}(1-d(\mathfrak q)^{-1}).
\]
The product runs over maximal ideals. For the unit ideal use $\Phi_R(R)=1$.
Call a rational prime outside the fixed exclusions \emph{admissible}
if it splits in $K$, $p\nmid N_p$ and it is non-Wieferich for $P$.
For a split prime either place of $K$ gives the same subgroup $R\overline P$
of $E(\mathbb F_p)$, since the actions differ by conjugation.
Let $A_M(X)$ count admissible $p\le X$ with $p\nmid M$, $M\mid n_p$
and $E[M]\subseteq R\overline P$. This last condition implies
complete splitting in $\mathbb Q(E[M])$ by the Frobenius criterion.

\subsection{A fixed-field hypothesis}
Let $\mathcal R_F(z)$ denote $R_{0,1,\infty}(z)$ in the field $F$,
with the normalization of Section~2. For $F=\QQ$ or $K$ write
$\mathcal H_F$ for the rate
\begin{equation}\label{r2F:abc}
 h(z)-\mathcal R_F(z)\ll_F 1+h(z)/L(h(z)),\qquad z\in F\setminus\{0,1\}.
\end{equation}
Hypothesis~\ref{qabc} is $\mathcal H_K$. It implies
$\mathcal H_{\QQ}$ since $\mathcal R_K\le\mathcal R_{\QQ}$ on rational arguments.
Alternatively assume the rational bound~\cite[\S V, item~4, (10)]{AlpFields}
in~\cite{AACrat}. Reorder the absolute entries of the primitive
triple for $z$ as $a+b=c$. Then $h(z)=\log c+O(1)$.
Taking logarithms and choosing the parameter as in Section~\ref{quant}
gives~\eqref{r2F:abc}.

\begin{theorem}\label{r2F:main}
Assume $\mathcal H_{\mathbb Q}$. For each integer $r\ge1$ there are a
fixed squarefree integer $c_r$, supported on split primes prime to $f$,
and a constant $C_r$ such that for every sufficiently large integer $M$
there are at least $r$ distinct admissible primes $p\nmid M$ with
\[
 n_p=c_r M,\qquad E[M]\subseteq R\overline P,\qquad
 \log p\le C_r V(M).
\]
For this exact order and these conditions the sum of $\log p$ is
$\asymp_r V(M)$. In particular, uniformly for all $M\ge1$ and
$\log X\ge C V(M)$, one has
\[
 \begin{array}{ll}
 A_M(X)\gg(\log X/V(M))^{1/2} &\text{under }\mathcal H_{\mathbb Q},\\[2pt]
 A_M(X)\gg\log X/V(M) &\text{under }\mathcal H_K .
 \end{array}
\]
The constants may depend on $E,P$, the excluded set and the indicated
height inequality.
\end{theorem}

Levels may meet the conductor. For $M$ the product of the split
primes up to $y$ prime to $f$, Mertens' theorem gives
$V(M)\asymp_R M^2/\log y$. The proof supplies a fixed
multiplier $c_r>1$.

Perucca~\cite[Main Theorem]{Perucca} prescribes valuations of the
order at a finite set of primes on a positive-density set of places.
Over $K(E[M])$ this permits order divisibility in the presence of
rational $M$-torsion at a fixed level. The lifting test modulo $p^2$
and containment of torsion in the specific orbit $R\overline P$
are additional conditions. In the proof of Theorem~\ref{general} a set of
$o(U)$ exceptional ideals up to norm $U$ could contain an entire
subfamily of order $U/M^2$ when $M$ varies.

\subsection{Loss of multiplicities}
Put $\mathcal D_F(Q)=D_F(Q)-R_F(Q)$. Write $v_\pp^+(Q)$ for the
formal valuation when $\overline Q=O$ and zero otherwise.
The following form of Lemma~\ref{height} also records the constants
needed when the field varies.

\begin{lemma}\label{r2F:loss}
There exists a fixed Belyi map $g$ of degree $a$ over $\QQ$ such
that for $x=\HH(Q)$ sufficiently large and every $Q\in E(F)$,
\begin{align*}
 h(g(Q))&=ax+O_E(1+\sqrt{x}),\\
 0\le\mathcal D_F(Q)&\le h(g(Q))-\mathcal R_F(g(Q))+O_E(1+\sqrt{x}).
\end{align*}
In particular $\mathcal H_F$ gives
$\mathcal D_F(Q)\ll_{E,F}x/L(x)$ for fixed $F$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{r2F:loss}]
Use the map in Lemma~\ref{height} and its reduced marked divisor
of degree $a$. The map, the divisor and the excluded rational primes
are fixed. The height comparison for every fixed divisor is absolute.
Above each excluded prime $p$, the sum of residue degrees is at most
$[F:\QQ]$, so the normalized radical costs at most $\log p$.
The local bounds away from $O$ in the proof of Lemma~\ref{height}
therefore give
\[
 \mathcal R_F(g(Q))\le R_F(Q)+(a-1)x+O_E(1+\sqrt{x}).
\]
Combine this with $D_F(Q)\le x+O_E(1)$ and the height comparison for
$g^*(\infty)$. All points above the marks have bounded height.
\end{proof}

For each invertible integral ideal $I$ of $R$ choose a generator
$\alpha$. All such ideals are principal by the CM class number theorem
since $j(E)\in\mathbb Q$, and endomorphisms are defined over $K$.
For a good place $\mathfrak p$ of $K$ write
$I_{\mathfrak p}=\operatorname{Ann}_R(\overline P)$ and put
\[
 U(I)=\frac12\sum_{I_{\mathfrak p}=I}
       v_{\mathfrak p}^+([\alpha]P)\log\mathrm N\mathfrak p.
\]
Write $W_0(I)$ for the same sum restricted to valuation one and
$p\nmid d(I)$, where $p$ is the rational prime below $\mathfrak p$.
Thus $W_0(I)=W(I)/2$ on the domain of Section~\ref{quant}.
We retain this normalized convention throughout the rest of the paper.

\begin{lemma}[Primitive mass and aggregate loss]\label{agg}
For any nonzero invertible $I$,
\begin{equation}\label{r2F:Streng}
 U(I)=H\Phi_R(I)+O_{E,P}(d(I)^{1/4}).
\end{equation}
Let $A=(\beta)$ be a nonzero integral principal ideal of norm $Z$.
Under $\mathcal H_K$, for any collection of distinct invertible
$I\supseteq A$ one has
\begin{equation}\label{r2F:aggregate}
 0\le\sum_I(U(I)-W_0(I))\ll Z/L(Z).
\end{equation}
Under $\mathcal H_{\mathbb Q}$ the same estimate holds if there is
a nonzero integer $n\in A$ with $n^2\le b_0 Z$ for a fixed $b_0$,
with an implied constant depending also on $b_0$.
With qualitative $abc$ over the corresponding field, replace the
upper bound in~\eqref{r2F:aggregate} by $o(Z)$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{agg}]
Equation~\eqref{r2F:Streng} is Streng's formula~\cite[(4.4)]{St}
with the logarithmic ideal norm normalized by $[K:\mathbb Q]=2$.
For a principal ideal the denominator is the one of $[\alpha]P$,
and the rank of apparition at a good prime is its annihilator
(pp.~193--195). Each omitted prime has just one rank of apparition.
Formula (4.4) applies to invertible ideals meeting the conductor
as well, by \cite[Lemma~4.3]{St}. Its Euler factor is the fraction of
units in $R/I$ by the Chinese remainder theorem over the maximal
ideals supporting this finite ring.
In Streng's notation $\|I\|^2=d(I)$, so one may take the exponent
of $\|I\|$ in the error to be $1/2$.
$[\beta]P$ has formal valuation at least that of $[\alpha]P$
at every place counted by $U(I)$, by integrality of endomorphisms at
good reduction. Each place belongs to at most one such $I$.
For $v\ge2$ use $v\le2(v-1)$ and Lemma~\ref{r2F:loss} with
$\widehat h([\beta]P)=ZH$. Discarding simple places over divisors of
$Z$ costs at most $\log Z$ since $d(I)\mid Z$.
Over $\QQ$ apply the same argument at $[n]P$, using $Z\mid n^2$.
The normalized counts agree after base change at the unramified
places outside the exclusions. Lemma~\ref{height} gives both
qualitative variants.
\end{proof}

\subsection{A fixed set of split primes absorbs the error}
Reserve a finite set $\mathcal S$ of split rational primes prime to
$f$. For a real $Y\ge3$ let $\mathcal L$ consist of the split rational
primes $\ell\le Y$ prime to $f$ outside $\mathcal S$. Set
$D=\prod_{\ell\in\mathcal L}\ell$. For any invertible integral ideal
$T$ put $A=DT$, $Z=D^2d(T)$ and consider the family
\begin{equation}\label{r2F:family}
 I=TJ,\qquad J=\prod_{\ell\in\mathcal L}J_\ell,\qquad
 J_\ell\in\{\mathfrak l,\overline{\mathfrak l},\ell R\},
 \qquad \ell R=\mathfrak l\overline{\mathfrak l}.
\end{equation}
These are distinct invertible ideals between $A$ and $T$.
The local choices force the maximum of the two exponents of
$J_\ell$ to be one. This will preserve a prescribed exact order
when $T$ has equal exponents at the two primes above $\ell$.

\begin{lemma}\label{r2F:boost}
For $Y$ sufficiently large
and $\log Z\ge Y$ one has
\[
 \sum_{I\ {\rm in}\ \eqref{r2F:family}}\Phi_R(I)
 \gg_{K,R,\mathcal S} Z\,\frac{\log Y}{L(Z)},\qquad
 \sum_{I\ {\rm in}\ \eqref{r2F:family}}\Phi_R(I)
 \asymp_{K,R,\mathcal S,Y}\Phi_R(T).
\]
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{r2F:boost}]
At $\ell\in\mathcal L$ let $u,v$ be the two exponents of $T$.
The three local weights divided by $\ell^{u+v+2}$ sum to
\[
 \frac{\varphi(\ell^{u+1})\varphi(\ell^{v+1})
 +\varphi(\ell^{u+1})\varphi(\ell^v)
 +\varphi(\ell^u)\varphi(\ell^{v+1})}{\ell^{u+v+2}}
 \ \ge\ (1-1/\ell)^2(1+2/\ell),
\]
where $\varphi(1)=1$. The product of the lower bounds is bounded
away from zero because the factors are $1-3/\ell^2+2/\ell^3$.
At the remaining primes the local factors are those of $\Phi_R(T)/d(T)$.
The primes over $\mathcal S$, the ramified primes and the primes
over the conductor cost a fixed positive factor. The inert factors
are bounded below in product by $\prod_{\ell}(1-\ell^{-2})$.

For $Y<\ell\le\log Z$ split and away from the conductor, the product
of the remaining factors is at least the product of
$1-1/\mathrm N\mathfrak q$ over all prime ideals of $\mathcal O_K$
with $Y<\mathrm N\mathfrak q\le\log Z$. The latter is
$\gg_K\log Y/L(Z)$ by the
number field Mertens theorem~\cite[Theorem~1]{GL}.
At norms $>\log Z$ there are at most
$\log Z/\log\log Z$ relevant prime ideals, each costing
$O(1/\log Z)$ in the negative logarithm of the product. This proves
the first bound. For the second use
$\Phi_R(T)\le\Phi_R(I)\le D^2\Phi_R(T)$, since $I\subseteq T$,
$[T:I]\le D^2$, and reduction on unit groups of finite rings is
surjective by their decomposition into local rings.
\end{proof}

\begin{lemma}\label{f:finite}
Fix $\mathcal S$. Assume $\mathcal H_K$, or assume $\mathcal H_{\QQ}$
and restrict to $T$ containing a nonzero rational integer $m$
with $m^2\le b_0d(T)$ for a fixed $b_0$. There is a fixed $Y$ such
that for all sufficiently large $d(T)$
\begin{equation}\label{r2F:mainweight}
 \sum_{I\ {\rm in}\ \eqref{r2F:family}}W_0(I)
 \ \ge\ \frac H2\sum_{I\ {\rm in}\ \eqref{r2F:family}}\Phi_R(I)
 \ \gg_Y\ \Phi_R(T).
\end{equation}
Each prime in these weights satisfies $\log p\ll_Y\Phi_R(T)$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{f:finite}]
In the rational case $Dm\in A$ and $(Dm)^2\le b_0Z$.
In the setting of \eqref{r2F:aggregate}, choose $Y$ so large that
$H$ times the first lower bound of Lemma~\ref{r2F:boost} exceeds
four times the upper bound in \eqref{r2F:aggregate}.
The implied constant in~\eqref{r2F:aggregate} is independent of $Y$.
Now fix $Y$ and let $d(T)$ tend to infinity. The sum of the errors in
\eqref{r2F:Streng} is $O_Y(Z^{1/4})=o_Y(Z/L(Z))$.
Subtracting the aggregate loss from the sum of~\eqref{r2F:Streng}
gives~\eqref{r2F:mainweight}. Finally
$\log p\le2U(I)\ll_Y\Phi_R(T)$ by Lemma~\ref{r2F:boost} and
$\Phi_R(T)\ge d(T)(\varphi(d(T))/d(T))^2=d(T)^{1-o(1)}$.
\end{proof}

\subsection{Transfer to rational primes}
\begin{lemma}\label{f:transfer}
For an asymmetric invertible ideal $I\ne\overline I$, each place in
$W_0(I)$ gives an admissible prime with order $e(I)$, the positive
generator of $I\cap\ZZ$. For any split good prime, even if
$I=I_\pp$ is noninvertible, and any $p\nmid M$,
\[
 E[M]\subseteq R\overline P\quad\Longleftrightarrow\quad I\subseteq MR .
\]
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{f:transfer}]
If $I\ne\overline I$ then every place contributing to $W_0(I)$ lies
above a split rational prime since conjugation fixes $P$. There
$R\overline P\simeq R/I$ has size $d(I)$ dividing $N_p$. We have
$p\nmid d(I)$ and $d(I)>1$. Hasse's bound $N_p<2p$ for $p\ge7$
implies $p\nmid N_p$. Since $[\bar\alpha][\alpha]=[d(I)]$ and
$[N_p/d(I)]$ has unit linear coefficient, simplicity persists at
$[N_p]P$. Here the linear coefficient of $[\bar\alpha]$ is
also a unit, since the product of the two coefficients is $d(I)$.
The definition of $I$ gives $n_p=e(I)$.
For the last equivalence, multiplication by $M$ on the finite group
$R/I$ has equal kernel and cokernel sizes. Consequently
\[
 \#(R/I)[M]=\# R/(I+MR)\le M^2,
\]
with equality precisely for $I\subseteq MR$. The geometric
$M$-torsion has $M^2$ elements. This calculation uses only the
identification $R\overline P\simeq R/I$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{r2F:main}]
Choose $s\ge1$ with $2^{s-1}\ge r$ and reserve $s$ distinct split
primes $q_1,\ldots,q_s$ away from the conductor, with product $b$.
At each one choose a prime ideal above it, fixing the choice at
$q_1$ and allowing both choices elsewhere. Write $B$ for the product
of the chosen ideals. For $T=MB$ the ideal $A=DT$ contains the
integer $n=DMb$ with $n^2=bZ$ since $d(T)=M^2 b$. We can therefore
use \eqref{r2F:mainweight} over $\mathbb Q$ with $b_0=b$, taking the
same $D$ for all choices.

For $I=MBJ$ in \eqref{r2F:family} the annihilator is asymmetric
at $q_1$. Also $e(I)=M e(BJ)=M bD$. Indeed $I\subseteq MR$ and
$MR\cap\mathbb Z=M\mathbb Z$. At each prime supporting $BJ$ the
maximum local exponent is exactly one, and $BJ$ has no other support.
The primitivity of $B$ relative to $M$ is unnecessary. Thus the
multiplier is $c_r=bD$. Since $V(M)\le\Phi_R(T)\le bV(M)$,
\eqref{r2F:mainweight} and the transfer supply a prime of the claimed
size for each $B$. A rational prime has only two conjugate places.
The orientation at $q_1$ distinguishes the chosen place, and the other
reserved primes recover $B$ from its annihilator. The resulting
primes are distinct. The same transfer gives the lower bound for
logarithmic mass since any one rational prime contributes at most
$\log p$ to the sum of the weights.
For the reverse bound any such annihilator lies between $c_r M R$
and $MR$, the second inclusion following from the kernel count above.
Thus it has the form $MJ'$ with $J'$ dividing $c_r R$. There are
only finitely many such $J'$, all invertible since $(c_r,f)=1$.
Equation~\eqref{r2F:Streng} and $\Phi_R(MJ')\le c_r^2 V(M)$
give the upper bound, even without the upper cutoff on $p$.

For the rational count apply the exact-order result with $r=1$ to
$kM$ in place of $M$. All integers $k$ above a fixed threshold with
$C_1 k^2 V(M)\le\log X$ work since $V(kM)\le k^2 V(M)$. The orders
$c_1 kM$ are distinct, giving the asserted square root after increasing
$C$.

For the linear count under $\mathcal H_K$, reserve just $q_1$ with
chosen ideal $\mathfrak q_1$ and fix $D$ from \eqref{r2F:mainweight}
over $K$. Let $B$ vary over principal integral ideals prime to
$Dq_1 f$ with $U/2<d(B)\le U$. There are $\gg_{D,E}U$ such ideals
for all sufficiently large $U$, by counting elements congruent to
one modulo $Dq_1 f R$ in a planar annulus of squared radii $U/2,U$
and dividing by at most $|R^\times|$. The lattice boundary error
is $O_{D,E}(\sqrt U+1)$ by tiling with a fixed fundamental
parallelogram. Apply \eqref{r2F:mainweight} to $T=M\mathfrak q_1B$.
The chosen place is determined by the orientation at $q_1$.
After dividing $I$ by $M\mathfrak q_1$, removing the prime ideals
over $D$ recovers $B$. Hence these primes are distinct and satisfy
$\log p\ll \Phi_R(T)\le q_1 U V(M)$ up to a fixed constant.
Take $U=c\log X/V(M)$ with $c>0$ sufficiently small. Increasing
the lower threshold on $\log X/V(M)$ ensures all norm thresholds
above. This proves the last assertion.
\end{proof}

\subsection{Ideal levels and simple primitive divisors}
\begin{corollary}\label{r2F:ideal}
Assume $\mathcal H_K$. For every fixed $r\ge1$ there is an integer
$a_r\ge1$ such that every sufficiently large invertible integral ideal
$T$ of $R$ has at least $r$ distinct admissible rational primes $p$
with a place $\mathfrak p$ over $p$ satisfying
\[
 a_rT\subseteq I_{\mathfrak p}\subseteq T,\qquad
 p\nmid a_r d(T),\qquad \log p\ll_r\Phi_R(T).
\]
In particular the subgroup killed by $T$ is rational in the reduction
at that place. There is a fixed finite family of points in $E(K)$ such
that for every such $T$ one of these points has a simple primitive
denominator prime at the exact ideal $T$.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{r2F:ideal}]
Reserve a split prime $q$ away from $f$ and choose the place
$\mathfrak q$ above it at which $T$ has the larger exponent, breaking
ties arbitrarily. Apply \eqref{r2F:mainweight} to
$T\mathfrak q^j$ for $1\le j\le r$. The absolute difference of the
two exponents at $q$ strictly increases with $j$, hence the selected
rational primes are distinct. Take $a_r=Dq^r$, discarding the primes
over $a_r$ if needed. Indeed each of these finitely many places
has a fixed annihilator and cannot contribute once $d(T)$ is large.
The size bound follows from $\Phi_R(T\mathfrak q^j)\le q^j\Phi_R(T)$.
Writing $T=(\tau)$, multiplication by $\tau$ on $R/I_{\mathfrak p}$
has kernel of size $d(T)$ by the cokernel calculation, equal to the
degree of $[\tau]$. Since $p\nmid d(T)$, this kernel realizes all
$T$-torsion. Finally write $I_{\mathfrak p}=T(\gamma)$, where
$(\gamma)=\mathfrak q^j J$ comes from a fixed finite list. Then
$[\gamma]P$ has reduction annihilator exactly $T$ by cancellation.
The valuation at $[\tau][\gamma]P$ is one by the definition of $W_0$.
Taking the points from both orientations of $q$ proves the claim.
\end{proof}

For any $0<\theta<1/2$, taking
$M=\operatorname{lcm}(1,\ldots,\lfloor\theta\log\log X\rfloor)$
gives $M=(\log X)^{\theta+o(1)}$ by the prime number theorem.
Theorem~\ref{r2F:main} then imposes every torsion level up to
$\lfloor\theta\log\log X\rfloor$ at once. Near the upper boundary
the exact criterion $\log X\ge C V(M)$ is preferable to replacing
$M$ by its asymptotic estimate.

\subsection{Sharp logarithmic mass in every sufficiently wide range of orders}

\begin{corollary}\label{r2F:cubic}
For $M\ge1$ and real $U\ge U_0(E,P)$ put
\[
 \mathcal M(M,U)=
 \sum_{\substack{p\ {\rm admissible},\ p\nmid M,\ E[M]\subseteq R\overline P\\
                   UM<n_p\le 2UM}}\log p .
\]
Under $\mathcal H_{\mathbb Q}$ one has
\[
             \mathcal M(M,U)\asymp_{E,P} U^3 V(M).
\]
The lower bound survives the additional restriction
$\log p\le C U^2 V(M)$. The upper bound is unconditional and
continues to hold without the lifting test modulo $p^2$.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{r2F:cubic}]
For the lower bound take $c_1$ from Theorem~\ref{r2F:main} and sum
its exact-order lower bounds for levels $jM$, with $U/c_1<j\le 2U/c_1$.
For large enough $U$ all these levels exceed the threshold and the
orders are distinct. Each contributes $\gg V(jM)$ with
$\log p\ll V(jM)$. We have
\[
 j^2 V(M)(\varphi(j)/j)^2\le V(jM)\le j^2 V(M),
\]
since over any rational prime there are at most two maximal ideals.
A positive proportion of $j$ in this interval have $\varphi(j)/j$
bounded below. Indeed for $x\ge1$,
\[
 \sum_{j\le x}(j/\varphi(j))^2
 \le x\prod_\ell\left(1+\frac{(1-1/\ell)^{-2}-1}{\ell}\right)\ll x
\]
by expansion into squarefree divisors. This proves the lower bound.

For the upper bound write $n=n_p=M j$, as follows from
$E[M]\subseteq R\overline P$ by the kernel count and the exponent
of $R\overline P$. Let $\mathcal Q$ be the set of maximal ideals
of $R$ over primes $\ell\mid M$ with $\ell\nmid fj$. For
$S\subseteq\mathcal Q$ set
\[
 A_S=(n)\prod_{\mathfrak q\in S}\mathfrak q^{-1}.
\]
These are integral invertible ideals. For any such ideal let $D(A_S)$
be the normalized logarithmic denominator of $[\alpha_S]P$ outside
the fixed exclusions, where $A_S=(\alpha_S)$. Streng~\cite[Theorem~3.21 and Corollary~3.9]{St} and the local argument proving~\eqref{multinv} give uniformly
\[
 D(A_S)=H d(A_S)+O_{E,P}(d(A_S)^{1/4}),
\]
the omitted places contributing $O(1+\log d(A_S))$.

At a fixed place let $v_S$ be this denominator valuation. Then
$v_S\le v_\varnothing$, and for nonempty $S$ one has
$v_S=\min_{\mathfrak q\in S}v_{\{\mathfrak q\}}$. Indeed
$A_S$ equals the ideal sum of the $A_{\{\mathfrak q\}}$ for
$\mathfrak q\in S$, by localization, and the formal filtration is
$R$-stable. Thus at that place inclusion-exclusion gives
$v_\varnothing-\max_{\mathfrak q\in\mathcal Q}v_{\{\mathfrak q\}}\ge0$
with the empty maximum zero. At either place over any prime in the
proposed count having order $n$, $v_\varnothing\ge1$ and every
singleton valuation is zero. Otherwise
$A_{\{\mathfrak q\}}\subseteq I_{\mathfrak p}\subseteq MR$,
impossible since $\ell\nmid j$ and the local exponent has dropped
by one. Consequently the log mass at this exact $n$ is at most
\[
 \sum_{S\subseteq\mathcal Q}(-1)^{|S|}D(A_S)
 = H n^2\prod_{\mathfrak q\in\mathcal Q}(1-d(\mathfrak q)^{-1})
        +O_{E,P}(n^{1/2}4^{\omega(n)}),
\]
where $\omega(n)$ counts distinct prime divisors. This argument
also covers noninvertible reduction annihilators. The error is
absorbed in the main term since $4^{\omega(n)}=n^{o(1)}$ and
the product is at least $(\varphi(n)/n)^2$. Reinstating factors above
the fixed conductor and those dividing $j$ shows that the bound is
$\ll_{E,P}j^2 V(M)(j/\varphi(j))^2$. Summing over $U<j\le2U$ with
the reciprocal mean above proves the upper estimate.
\end{proof}

\subsection{The degree of the division field}
\begin{corollary}\label{f:degree}
Write $L_M=\mathbb Q(E[M])$, $d_M=[L_M:\mathbb Q]$ and let $\Delta_M$
be the absolute discriminant of $L_M$. Uniformly for all $M$,
\[
 V(M)/|R^\times|\le d_M\le 2 V(M).
\]
Under $\mathcal H_{\QQ}$ the primes in Theorem~\ref{r2F:main}
of exact order $c_rM$ split completely in $L_M$ and, for large $M$,
satisfy
\[
 p\le \exp(C'_r d_M)\le |\Delta_M|^{C''_r/\log M}.
\]
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{f:degree}]
Indeed the ring class field $K(j(E))$ is $K$ here. The reduced
Cartan surjectivity theorem of Stevenhagen, in
Bourdon--Clark~\cite[Theorem~1.4]{BC},
shows that the image over $K$ surjects onto
$(R/MR)^\times/\operatorname{im}(R^\times)$ and lies in
$(R/MR)^\times$. Its size is $[K L_M:K]$, between $d_M/2$ and $d_M$.
This argument includes $M$ sharing factors with the conductor.
Thus $V(M)\asymp_R d_M$, giving the first size bound and allowing
$d_M$ in place of $V(M)$ throughout the uniform counts.
In fact the Weil pairing puts $\mathbb Q(\mu_M)$ inside $L_M$.
The relative discriminant formula and the cyclotomic discriminant
formula give
\[
 \frac{\log|\Delta_M|}{d_M}\ge
 \log M-\sum_{\ell\mid M}\frac{\log\ell}{\ell-1}
 \ge \tfrac12\log M-\log 2.
\]
The prime $2$ costs at most $\log2$ and the remaining
sum is at most $\tfrac12\sum_{\ell\mid M}\log\ell$.
This gives the discriminant bound after increasing $C''_r$.
\end{proof}

\section{Exact annihilators by translation by torsion}\label{sec:exactcm}
Verzobio~\cite[Theorem~1.8]{Ver} studies primitive divisors for
sequences translated by fixed torsion. Here both the torsion
subgroup and the field may vary with the index. The use of its
generators parallels the use of primitive roots of unity in
\cite{Stewart}. This section uses the normalization $W_0=W/2$
of Section~\ref{sec:r2F}.

\subsection{Height hypotheses on torsion fields}
It suffices to impose the following hypotheses on
$L=K(E[D])$ for squarefree ideals $D$ supported away from $f$,
including $D=R$. Here $E[D]$ denotes the common kernel of the
endomorphisms in $D$, $l=[L:\QQ]$ and
$\mathrm{rd}(L)=|\mathrm{disc}(L)|^{1/l}$.
\begin{hypothesis}\label{g:inputs}
Use either of the following conditions for $z\in L\setminus\{0,1\}$.
\begin{itemize}
\item[(T)] For some fixed $a_0\ge1$ and each $\epsilon>0$, a
single constant $C_\epsilon$ works for every such $L$ in
\[
 (1-\epsilon)h(z)\le\mathcal R_L(z)+
 C_\epsilon\big(l(1+\log\mathrm{rd}(L))\big)^{a_0}.
\]
\item[(Q)] There is an absolute constant $b>0$ such that for each
field $L$ in this family there is a threshold $t_0(L)$. For all integers
$t\ge t_0(L)$ and $z\in L\setminus\{0,1\}$,
\[
 h(z)\le (1+1/(t+1))\mathcal R_L(z)+\exp(\exp(b(t+2))).
\]
\end{itemize}
\end{hypothesis}

For a quantitative conclusion we isolate a stronger sufficient
inequality. Put $A(t)=2^{2^{16}(t+2)}$, $B(t)=2^{2^{13}(t+2)}$.
Assume for every integer $t\ge1$ and all the above $L,z$ that
\begin{equation}\label{unif:abc}
 h(z)\le\left(1+\frac1{t+1}\right)\mathcal R_L(z)+
 2^{A(t)}\left(\log\mathrm{rd}(L)+(1+\log l)^{B(t)}\right).
\end{equation}
This is the form of \cite[\S V, item~5, (13)]{AlpFields} used here.
For fixed $t$, $(1+\log l)^{B(t)}\ll_t l$, so it implies (T)
with $a_0=1$. For fixed $L$ the double logarithm of the additive
term is at most $O(t)+O_L(1)$ with an absolute linear coefficient,
giving (Q). In (Q) a common $b$ is required despite the dependence
of $t_0$ on $L$. Neither of the two conditions is inferred here
from the sole fixed-field Hypothesis~\ref{qabc}.

\begin{theorem}\label{g:exact}
Assume (T) or (Q). As the norm $N=d(I)$ of an invertible integral
ideal of $R$ tends to infinity, uniformly in those ideals,
\[
                   W_0(I)=(H+o(1))\Phi_R(I).
\]
With the uniform bound~\eqref{unif:abc} one has the rate
\[
 W_0(I)=H\Phi_R(I)+O_{E,P}\big(\Phi_R(I)/\log\log N\big).
\]
For every sufficiently large asymmetric $I$ there is an admissible rational prime $p$
with a place $\mathfrak p$ satisfying $I_{\mathfrak p}=I$ and
\[
       p\gg_{E,P}\Phi_R(I)^2,\qquad
       \log p\le (2H+o(1))\Phi_R(I).
\]
For these $I$ a positive proportion of the logarithmic mass occurs
above $c_{E,P}\Phi_R(I)^2$ for some $c_{E,P}>0$.
\end{theorem}

\begin{corollary}\label{g:order}
Under either hypothesis of Theorem~\ref{g:exact}, let $M\ge1$ and let $b>1$ be a squarefree product of split primes
away from $f$. For all sufficiently large $bM^2$, uniformly in $b,M$,
there are at least $2^{\omega(b)-1}$ distinct admissible primes with
\[
 n_p=bM,\qquad E[M]\subseteq R\overline P,\qquad
 p\gg_{E,P}(\varphi(b)V(M))^2,\qquad
 \log p\ll_{E,P} bV(M).
\]
In particular one may prescribe the auxiliary split prime. More generally, if $n/M$
is integral and has a split prime factor away from $f$, then for all
sufficiently large $n$ the order $n$ and the level $M$ occur together.
\end{corollary}

\subsection{Localizing the loss at the generators}
Given $I$ and $3\le Y<\sqrt N$, form $D$ as the product of the distinct
maximal ideals containing $I$ above rational primes $\ell\le Y$,
$\ell\nmid f$. These ideals are invertible and local factorization
gives $I=DJ$ with $J$ integral and invertible. Write $D=(\delta)$,
$J=(\beta)$, $d=d(D)$, and $L=K(E[D])$. For $D=R$ use $E[D]=\{O\}$.

\begin{lemma}\label{g:localize}
For these choices,
\begin{equation}\label{g:loc}
 0\le U(I)-W_0(I)\le \log N+
 2\sum_{\operatorname{Ann}(T)=D}\mathcal D_L([\beta]P-T).
\end{equation}
The sum runs over $\Phi_R(D)$ generators. Each translated point has height $x=HN/d$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{g:localize}]
At every place counted by $U(I)$ the reduction of $[\beta]P$ has
annihilator $D$, by cancellation.

No such place lies above a divisor of $d$. Indeed, if $p\mid N$,
then $p$ divides the exponent of the additive group of $R/I$.
That exponent is $n_p$, since an integer kills the cyclic $R$-module
precisely when it kills its generator. The Hasse bound gives $N_p=p$
for $p\ge7$ in this case, as $P$ is rational. Then $pR\subset I$ and
$N\le p^2$, impossible for $p\le Y$.

Write $E(\mathbb C)=\mathbb C/\Lambda$. The kernel of $[\delta]$
is $\delta^{-1}\Lambda/\Lambda\simeq\Lambda/\delta\Lambda$.
At every maximal ideal dividing $D$, the localized lattice is
torsion-free of rank one over a discrete valuation ring. It is
therefore free there. The Chinese remainder theorem gives
$E[D]\simeq R/D$ and precisely $\Phi_R(D)$ generators.
At any extension of the given place
to $L$, reduction identifies the geometric kernels of $[\delta]$,
by good reduction and $p\nmid d$. There is exactly one generator $T$
reducing to $[\beta]\overline P$. The extension is unramified there,
and $[\delta]$ has unit linear coefficient on the formal group
since its composition with its conjugate is $[d]$. Therefore
\[
 v_{\mathfrak P}^+([\beta]P-T)=v_{\mathfrak p}^+([\delta\beta]P).
\]
Summing over the extensions preserves normalized weights, since
\[
 \frac{1}{[L:\QQ]}\sum_{\mathfrak P\mid\pp}\log\Norm\mathfrak P
 =\frac{1}{[K:\QQ]}\log\Norm\pp
\]
at these unramified places. Each valuation
$v\ge2$ costs at most $2(v-1)$. The simple places over $p\mid N$
cost at most $\log N$, proving~\eqref{g:loc}. Finally
$\HH([\beta]P-T)=\HH([\beta]P)=H d(J)=HN/d$
by invariance under torsion translation.
\end{proof}

\subsection{The contribution of small primes}
\begin{lemma}[Application of Freiberg and Pollack]\label{g:small}
If $I\ne\overline I$ and $0<c\le1$ is fixed, then for all
sufficiently large $N=d(I)$ the part of $W_0(I)$ over
$p\le c\Phi_R(I)^2$ is at most $C_R c\Phi_R(I)$, where $C_R$
is independent of $c$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{g:small}]
By Lemma~\ref{f:transfer} each such place gives a split prime,
and at most one place over each prime occurs for $I$. Write
$\mathcal O_K$ for the maximal order.
Frobenius commutes with the reduced $R$-action, which is defined
over $\mathbb F_p$. In the rational endomorphism algebra its centralizer
condition places Frobenius in $K$ (the centralizer of a quadratic
subfield in a quaternion algebra is that subfield).
Thus it is represented by $\pi\in\mathcal O_K$ of norm $p$. As
$f(\pi-1)\in R$ kills $\overline P$, we have
\begin{align*}
 \pi&\equiv1\pmod{\mathfrak a},&
 \mathfrak a&=I\OO_K/\gcd(I\OO_K,f\OO_K),\\
 A&=\mathrm N\mathfrak a\asymp_R N,&
 \Phi_K(\mathfrak a)&\asymp_R\Phi_R(I).
\end{align*}
Here $\Phi_K$ denotes the unit count in the maximal order.
Extension preserves the norm of a principal ideal, and the factors
at primes over $f$ change by bounded amounts. The ideal
$\mathfrak a$ is principal. Indeed the extension map from
$\operatorname{Pic}(R)$ onto $\operatorname{Pic}(\OO_K)$ is
surjective by representing classes away from $f$ and contracting,
and $\operatorname{Pic}(R)=1$. Write $\mathfrak a=(\mu)$.
For $x=c\Phi_R(I)^2$ we have $\log(x/A)\sim\log N$ since
$\Phi_R(I)=N^{1-o(1)}$. Thus $A<x$ eventually. With residue
class $1$ modulo $\mu$, Freiberg and Pollack~\cite[Lemma~2.2]{FP}
give
\[
 \#\{\pi\in\OO_K:\ \pi\text{ prime},\ \mathrm N\pi\le x,\
                    \pi\equiv1\bmod\mu\}
 \ll_K\frac{x}{\Phi_K(\mathfrak a)\log(x/A)}.
\]
Distinct rational primes yield distinct norms. Multiplication by
$\tfrac12\log x$ gives the assertion since $\log x/\log(x/A)\to2$.
\end{proof}

\begin{corollary}\label{g:fixed}
In Theorem~\ref{r2F:main} the $r$ primes of exact order $c_rM$
can also satisfy $p\gg_r V(M)^2$. The lower bound for the mass at
that order persists with this additional restriction.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{g:fixed}]
For each choice of $B$ in that proof, all the ideals in
\eqref{r2F:family} are asymmetric. Apply Lemma~\ref{g:small} to
each and choose $c$ with $C_R c<H/4$. Equation~\eqref{r2F:mainweight}
leaves at least $(H/4)\sum_I\Phi_R(I)$ above the individual
thresholds. Each $\Phi_R(I)\ge V(M)$, and the same orientation
argument separates the rational primes.
\end{proof}

\subsection{Uniformity in the ideal}
\begin{proof}[Proof of Theorem~\ref{g:exact}]
Let $x=HN/d$ and apply Lemma~\ref{r2F:loss} to the translated points
in Lemma~\ref{g:localize}. Under (T) it gives, for any fixed
$\epsilon>0$,
\[
 \mathcal D_L([\beta]P-T)\le C_E\epsilon x+
 O_{E,\epsilon}\big(1+\sqrt x+(l(1+\log\mathrm{rd}(L)))^{a_0}\big).
\]
Under (Q) the same loss is $\ll_{E,b} x/\log\log x$ once $x$ is
sufficiently large depending on $L$. Indeed use
$t=\lfloor(\log\log x)/(2b)\rfloor$, eventually above $t_0(L)$.
Then $\exp(\exp(b(t+2)))=x^{o(1)}$, and the constant in the loss
bound is independent of $L$.

\emph{Polynomial field cost.}
Take $Y=c_0\log N$ for a sufficiently small $c_0>0$ depending
on $a_0$. Chebyshev's estimate gives
$d\le\prod_{\ell\le Y,\ \ell\ {\rm prime}}\ell^2\le N^{1/(8a_0)}$.
Since $E[D]\subseteq E[d]$, we have $l\le 2d^4$.
Good reduction away from the fixed primes and divisors of $d$
gives unramified torsion there. At each remaining rational prime $q$,
the different exponent at ramification index $e$ is at most
$e-1+e v_q(e)$, by differentiating an Eisenstein polynomial over the
maximal unramified subextension (the nonzero terms have distinct
valuations modulo $e$). Thus
\[
 \log\mathrm{rd}(L)\le
 \sum_{q\ {\rm ramified}}(\log q+\log l)\ll_E(\log(2d))^2.
\]
Hence $(l(1+\log\mathrm{rd}(L)))^{a_0}
\ll_{E,a_0}N^{1/2}(\log N)^{2a_0}=o(x)$.
Also $\Phi_R(I)/N\asymp_R\Phi_R(D)/d$.
Indeed the conductor contributes only finitely many possible factors.
There are at most $\log N/\log Y$ other omitted factors and each
has reciprocal norm at most $1/Y$. The assertion under (T) follows
from \eqref{g:loc} by letting $\epsilon$ tend to zero and using
\eqref{r2F:Streng}. Here and below $\Phi_R(I)\ge
N(\varphi(N)/N)^2=N^{1-o(1)}$.

\emph{Quantitative field cost.}
Under~\eqref{unif:abc} use $a_0=1$ and the same choice of $Y$.
The logarithm of its additive error is
\[
 O_E\big(\exp(C_0(t+2))(1+\log\log N)\big)
\]
for an absolute $C_0$, by the bounds on degree and discriminant.
Take $t=\lfloor(\log\log N)/(3C_0)\rfloor$. The error is $N^{o(1)}$,
so the Belyi argument gives $\mathcal D_L\ll_E x/\log\log N$
uniformly for these points. This proves the claimed rate.

\emph{Fixed fields with common coefficient.}
Assume (Q) and fix $Y$. There are now
finitely many possible $L$. Mertens' theorem for $K$ gives, for large
$N$ depending on $Y$,
\[
 \frac{\Phi_R(I)}N\gg_R\frac{\Phi_R(D)}d
                   \frac{\log Y}{\log\log N}.
\]
To see this, include all prime ideals with norm between $Y$ and
$\log N$ in the omitted product, absorbing conductor factors into
the constant. Larger norms cost a bounded factor as before.
Thus the limsup of $(U-W_0)/\Phi_R(I)$ is $O_{E,P}(1/\log Y)$,
with constant independent of $Y$. Send $Y$ to infinity.

In all three cases, for $I\ne\overline I$ choose $c$ with
$C_Rc<H/4$ in Lemma~\ref{g:small}. At least half the mass remains
above $c\Phi_R(I)^2$ for large $N$. Every contributing prime
satisfies $\tfrac12\log p\le U(I)$, giving the upper bound
by~\eqref{r2F:Streng}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{g:order}]
Take $I=MR\prod_{\ell\mid b}\mathfrak l$ with one of the two
maximal ideals above each $\ell$. These ideals are asymmetric,
$d(I)=bM^2$, and $I\cap\mathbb Z=bM\mathbb Z$, by cancellation
of $M$ and reduction at the chosen primes. We have
$\varphi(b)V(M)\le\Phi_R(I)\le bV(M)$, also when $b,M$ share factors.
Lemma~\ref{f:transfer} gives the level condition. Distinct conjugate
pairs cannot give the same rational prime. For the last assertion
use $b=\ell$, a split prime divisor of $n/M$, with the larger level
$n/\ell$, a multiple of $M$.
\end{proof}

\subsection{Many large witnesses for a single exact order}

Put $n=mM$ and write $\mathcal S(m)$ for the split rational primes
$\ell\mid m$ away from $f$. Define
\[
 B(m)=\prod_{\ell\in\mathcal S(m)}(1+2v_\ell(m)),\qquad
 J(m,M)=\prod_{\ell\in\mathcal S(m)}
 \left(1+2\frac{\sum_{j=v_\ell(M)}^{v_\ell(n)-1}\varphi(\ell^j)}
                   {\varphi(\ell^{v_\ell(n)})}\right).
\]
The next assertions concern admissible primes with
$n_p=n$ and $E[M]\subseteq R\overline P$. Each rational prime is counted once.

\begin{theorem}\label{g:many}
Assume (T) or (Q).
\begin{enumerate}
\item Uniformly for $n$ sufficiently large there are at least
$(B(m)-1)/2$ such primes with
\[
     p\gg_{E,P}(V(n)/m)^2,\qquad
     \log p\le (2H+o(1))V(n).
\]
The primes arising from the asymmetric ideals described in the
proof, with no lower size restriction, have total
logarithmic weight $(H+o(1))V(n)(J(m,M)-1)$.
\item Outside a set of $m$ of natural density zero, simultaneously
for every $M\ge1$, there are at least
\[
           (\log m)^{(\log 3)/2-o(1)}
\]
such primes satisfying $p\ge n^{4-o(1)}$ and
$\log p\le(2H+o(1))V(n)$ as $m\to\infty$.
\end{enumerate}
The second assertion remains valid under qualitative
$abc_K$ alone when $M$ is fixed, or even uniformly in the family
$V(M)/M^2\ge c_*$ for any fixed $c_*>0$.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{g:many}]
Starting from $nR$, vary only the primes in $\mathcal S(m)$.
At each such prime let $e=v_\ell(n)$, $t=v_\ell(M)$ and replace
the two exponents $(e,e)$ by either $(e,j)$ or $(j,e)$,
$t\le j\le e$, counting $(e,e)$ once. Localizing shows
$I\subseteq MR$, $I\cap\mathbb Z=n\mathbb Z$, and $I$ remains
invertible. Exactly one of the $B(m)$ ideals is invariant under
conjugation. Moreover
\[
 d(I)\ge n^2/m,\qquad
 \Phi_R(I)\ge V(n)d(I)/n^2,\qquad \Phi_R(I)\le V(n).
\]
The lower bound follows by dropping Euler factors, the upper one
by monotonicity of $\varphi(\ell^j)$. Apply Theorem~\ref{g:exact}
to the asymmetric ideals. Sum their weights $W_0(I)$.
The exclusions are conjugation-stable. Each prime contributes two
halves, one in each conjugate ideal. The sum of $\Phi_R(I)$ over
all choices is the product $V(n)J(m,M)$, from which we remove
$V(n)$. The relative error is uniform term by term on what remains.

\emph{Simultaneous variation of the level.}
On a dyadic block $Y<m\le2Y$ put $L=\log\log Y$, $y=Y^{1/L^2}$.
Count the primes in $\mathcal S(m)$ at most $y$. Their number $k$
has mean
$\tfrac12\log\log y+O_K(1)=(\tfrac12+o(1))L$
by Mertens in arithmetic progressions for the fixed splitting character.
The variance is $O_K(L+y^2/Y)$, since divisibility by one prime
or by two distinct primes has frequency equal to the reciprocal
of their product with error $O(1/Y)$. Also the expected logarithm of
their product is $O(\log y)$, by the prime harmonic sum with weight
$\log\ell$. Chebyshev with deviation $L^{3/4}$ and Markov with threshold
$(\log Y)/L$ show that outside $o(Y)$ exceptions
$k=(\tfrac12+o(1))L$ and the product is at most $Y^{1/L}$.
Use just those primes and just $j=e,e-1$. This gives
$(3^k-1)/2$ conjugate pairs with $d(I)\ge n^2/Y^{1/L}$.
Since $Y\le n$ and $V(n)=n^{2-o(1)}$, these choices have
$\Phi_R(I)\ge n^{2-o(1)}$ uniformly in $M$. Theorem~\ref{g:exact}
gives $p\ge n^{4-o(1)}$, and
$3^k=(\log m)^{(\log3)/2+o(1)}$.
The exceptional blocks combine to a set of natural density zero
by geometric summation.

\emph{Levels with bounded totient loss.}
Qualitative $abc_K$ means that
$(1-\epsilon)h(z)\le\mathcal R_K(z)+O_{K,\epsilon}(1)$ for every fixed
$\epsilon>0$. Lemma~\ref{agg} with $A=I$ gives $U(I)-W_0(I)=o(d(I))$ uniformly, by
applying the loss bound to the generator of $I$ itself. Let
$\rho(Y)$ bound the supremum of $(U(I)-W_0(I))/d(I)$ for $d(I)\ge Y$,
with $\rho(Y)>0$ tending to zero. The mean of
$\log(m^2/V(m))$ on the block is bounded, since it is at most the
mean of $O(\sum_{\ell\mid m}1/\ell)$, with $\ell$ prime.
Thus $V(m)/m^2\ge\sqrt{\rho(Y)}$ off $o(Y)$ exceptions. Now
\[
 \Phi_R(I)/d(I)\ge V(n)/n^2\ge
 (V(m)/m^2)(V(M)/M^2)\ge c_*\sqrt{\rho(Y)} .
\]
Since $d(I)\ge n\ge Y$, this gives $U(I)-W_0(I)=o(\Phi_R(I))$
on all retained choices, so Lemma~\ref{g:small} applies with positive remaining mass.
\end{proof}

\begin{corollary}\label{g:rational}
Under qualitative rational $abc$ alone, for each fixed $M,r\ge1$
and every $\epsilon>0$ there is a constant $c>0$ such that a set
of $m$ of lower density at least $1-\epsilon$ has at least $r$
such primes with $p\ge c n^4$.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{g:rational}]
Fix $k$ with $(3^k-1)/2\ge r$. Choose a finite set of split primes
away from $f$ so that at least $k$ divide $m$ outside a set of
upper density below $\epsilon/2$. This follows from the divergent
reciprocal sum and the same variance argument applied to all split primes up to a fixed cutoff. Use only those primes and $j=e,e-1$.
Then $d(I)\gg n^2$ with a fixed constant. Discard a further set
of upper density at most $\epsilon/2$ to ensure $V(m)/m^2\gg_\epsilon1$
by the bounded mean above. As $n\in I$, the rational variant of
\eqref{r2F:aggregate} with qualitative $abc$ gives
$U(I)-W_0(I)=o(n^2)$ from $[n]P$. Since $\Phi_R(I)\gg n^2$,
the preceding argument applies for all large retained $m$.
\end{proof}

\begin{proposition}[Growing multiplicity over the rational field]\label{g:qmany}
Assume qualitative rational $abc$ and fix $c_*>0$. There is a
function $r(m)\to\infty$ such that, outside a set of $m$ of density
zero, simultaneously for all $M$ with $V(M)\ge c_*M^2$, at least
$r(m)$ distinct admissible primes satisfy
\[
 n_p=n=mM,\quad E[M]\subseteq R\overline P,\quad
 p\ge n^{4-o(1)},\quad \log p\le(2H+o(1))V(n).
\]
Under $\mathcal H_{\QQ}$ one may take
$r(m)=(\log\log\log m)^{(\log3)/2-o(1)}$.
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{g:qmany}]
For $Y<m\le2Y$ choose $\eta=\eta(Y)\to0$ with
$\eta\ge 1/L(Y)$ and such that, for every $n\ge Y$,
\[
 \sum_{\substack{I\supseteq nR\\I\ {\rm invertible}}}
             (U(I)-W_0(I))\le\eta n^2 .
\]
This follows from Lemma~\ref{agg} with $A=nR$. Under
$\mathcal H_{\QQ}$ we may use $\eta=C/L(Y)$ for a fixed large $C$.
Put $u=\log(1/\eta)$ and $y=\exp(u/\log u)$ for large $Y$.
Let $k$ count the split primes $\ell\mid m$ away from $f$ with
$\ell\le y$, and $D_m$ be their product. We have $y=Y^{o(1)}$.
The mean and variance calculation in Theorem~\ref{g:many} gives
$k=(\tfrac12+o(1))\log\log y$ outside $o(Y)$ exceptions.
The means of $\log D_m$ and $\log(m^2/V(m))$ are respectively
$O(\log y)$ and $O(1)$. Markov's inequality with threshold $u/4$
for each excludes only $o(Y)$ more values, leaving
\[
 D_m\le \eta^{-1/4},\qquad V(m)/m^2\ge\eta^{1/4}.
\]
For these $k$ primes use the three choices of exponents in
Theorem~\ref{g:many}, reducing at most one exponent by one. Then
$nR\subseteq I\subseteq MR$, $e(I)=n$, and
\[
 \Phi_R(I)\ge V(n)/D_m\ge c_* n^2\eta^{1/2}.
\]
Thus the loss at every such ideal is at most
$c_*^{-1}\eta^{1/2}\Phi_R(I)$. Since $\eta\ge1/L(Y)$, the
weight is $(H+o(1))\Phi_R(I)$ by~\eqref{r2F:Streng} and
$\Phi_R(I)\ge n^{2-o(1)}$. Lemmas~\ref{f:transfer} and~\ref{g:small}
give a prime in the stated range for each of $(3^k-1)/2$
asymmetric pairs. These estimates are uniform in $M$.
As $\log y=u/\log u$, the pair count is at least
$u^{(\log3)/2-o(1)}$. Sum the exceptional sets on dyadic
blocks. In the quantitative case $u=\log\log\log m+O(1)$
there, which proves the explicit bound.
\end{proof}

\section{Code and reproducibility}
The certificate in Proposition~\ref{gauss:example} is self-contained.
For an independent addition test use the Zenodo supplement~\cite{data},
\href{https://doi.org/10.5281/zenodo.25250981}{doi:10.5281/zenodo.25250981}.
From its root run \texttt{python3 XIa/checks/gaussian.py}
with Python 3.10 or later, assertions enabled. The program uses
only integer arithmetic and the standard library. Its transcript
is \path{XIa/checks/gaussian.txt}. For each of the four pairs
$(m,p)$ it tests primality by trial division, verifies every affine
addition modulo $p^2$ through $(m-1)P$, checks all slope denominators
are units, and tests $(x((m-1)P)-x(P))/p\ne0\bmod p$. This quotient
uses a different chord from the one in the printed certificate. It
then enumerates the roots modulo $m$, identifies the two
orientations from the coordinates, and compares their union over
the two primes with the complete root set. No prime search or
height estimate is inferred from these four tests.

\section{Conclusions}
The split prime count results from having a two-dimensional
lattice of CM endomorphisms, a small total error after inversion
and an exact local test of multiplicity one. The weight
$\log p$ gives asymptotics by orbit size. The content of the
annihilator explains the gain from allowing the orbit to be
larger than the cyclic subgroup at a prescribed rational order.
The quantitative estimate in Theorem~\ref{qorder} also gives
a pointwise conclusion at every sufficiently large split order
prime to the discriminant. For levels meeting the conductor,
Lemma~\ref{f:finite} controls the total loss across a fixed family
of ideals. Under the torsion-field hypotheses, the restriction to
generators in Lemma~\ref{g:localize} instead gives a relative
estimate at each invertible index. An asymptotic count by
prime size and a comparable logarithmic lower bound without
complex multiplication remain open in this approach.

\section*{Use of artificial intelligence}
ChatGPT and Codex assisted with literature searches, the exploration
and review of arguments, finite computations and editing.

\end{document}